\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,booktabs,array}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{fancyhdr}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\ii}{\mathrm i}
\newcommand{\Herm}{\operatorname{Herm}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\dd}{\mathrm d}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\allowdisplaybreaks[2]
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\spec}{\operatorname{spec}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\essinf}{\operatorname*{ess\,inf}}
\newcommand{\esssup}{\operatorname*{ess\,sup}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\ran}{\operatorname{ran}}
\newcommand{\cN}{\mathcal N}
\newcommand{\cS}{\mathcal S}
\newcommand{\cH}{\mathcal H}
\newcommand{\cD}{\mathcal D}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\one}{\mathbf 1}
\newcommand{\bZ}{\mathbb Z}
\hypersetup{pdfauthor={Yangcheng Li},pdftitle={Common Light Cones and Spatial Dimension from Neutral Spectral Thresholds},pdfsubject={Fermion propagation, particle-hole spectra and inverse problems},pdfdisplaydoctitle=true}
\title{\vspace{-1.6em}\bfseries Common Light Cones and Spatial Dimension\\[.14em] from Neutral Spectral Thresholds}
\author{Yangcheng Li\\[.3em]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou, China\\[.15em]
\small\href{mailto:liyc@m.scnu.edu.cn}{\texttt{liyc@m.scnu.edu.cn}}}
\date{}
\begin{document}
\maketitle
\thispagestyle{plain}
\vspace{-1.1em}
\begin{abstract}
A slower fermion field can be invisible at the outer propagation front. Can the least energy of a neutral particle--hole excitation detect every slower field? For finite affine Hermitian symbols in $d\ge2$ spatial dimensions we characterize the finite sets of oriented transfers for which agreement of the two asymptotic slopes forces a common Clifford relation. Exactly $d+1$ well-chosen rays suffice. Agreement through order one also fixes the form of the mass term, restricts the filling and determines the edge at every transfer. At a single scale we prove a rank-independent square-root estimate. The minimum number of fixed rays for a linear estimate is $d(d+3)/2$. We also obtain sharp error bounds for integrated spectral data. A separate persistence test at a band crossing forces two levels and three spatial dimensions under a transversality hypothesis. In the selected class, allowing the last vacuum projection to depend on earlier readings reduces the worst-case count for unrestricted shifts from $d+4$ to $d+3$ regular momenta.
\end{abstract}


\section{Introduction}

Suppose that a localized disturbance can propagate as fast as one unit of distance per unit of time. A second field with speed one half may leave this front unchanged. It can, however, carry a prescribed large momentum at a lower energy. This suggests comparing two measurements on the same system. The first follows the fastest disturbance. The second records the cheapest neutral excitation. Under what conditions does their agreement force every field to have the same characteristic cone?

We address this question for a translation-invariant free fermion system with finitely many internal components. A common time parameter and a momentum chart are given. The shape of the propagation body, the number of speeds and the form of the constant part of the generator are unknown. Neutrality permits transitions between occupied and unoccupied states, including those in different internal sectors. This last proviso matters whenever there are several species.

\subsection{The two measurements}

Let $d\ge2$ and consider an $r$-dimensional Hermitian matrix pencil
\begin{equation}\label{eq:model}
 H(p)=A(p)+B,\qquad A(p)=\sum_{j=1}^d p_j A_j,\qquad p\in\R^d .
\end{equation}
The front has support function and convex body
\begin{equation}\label{eq:front}
 h(n)=\lambda_{\max} A(n),\qquad
 K=\{u\in\R^d:u\cdot n\le h(n)\ \text{for all }n\}.
\end{equation}
We assume $0\in\operatorname{int}K$, equivalently $h(n)>0$ for every $n\ne0$. This ensures strictly positive and strictly negative principal velocities in each direction. Section~\ref{sec:obs} derives the affine form from a shrinking-support condition and explains how to read the front.

Write $E_i(p)$ for the ordered eigenvalues of $H(p)$. In the reference preparation every level below zero is filled and every level at or above zero is empty. Denote the largest filled energy by $f(p)$ and the smallest empty energy by $e(p)$, with values $-\infty$ and $+\infty$ respectively if the relevant set is empty. Our second observable is
\begin{equation}\label{eq:edge}
 \nu(k)=\essinf_{q\in\R^d}\big[e(q+k)-f(q)\big].
\end{equation}
A transfer $k$ fixes the momentum difference of the two states. It leaves the internal momentum $q$ free in \emph{all} directions. Measuring the spectrum of $H$ on a few lines would give different information.

Write $\cN=\{n_1,\ldots,n_N\}$ for a fixed finite set of distinct oriented unit vectors. We call it \emph{determining} if it spans $\R^d$ and there is no pair $(G,w)$ such that
\begin{equation}\label{eq:bad}
 G=G^{\mathsf T}>0,\qquad w\cdot n_i=|n_i|_G\quad(1\le i\le N),
 \qquad |p|_G^2=p^{\mathsf T}Gp .
\end{equation}
Equivalently, for every $G>0$ the points $n_i/|n_i|_G$ affinely span $\R^d$. Indeed a containing hyperplane either passes through zero or can be normalized to have right side one. Positive rescaling of individual vectors does not affect this condition.

The scale $t>0$ in the tests below has the role of momentum. For each tested $n$ consider the conditions
\begin{align}
 &\liminf_{t\to\infty}\nu(tn)/t\ \ge h(n), \tag{R}\label{test:R}\\
 &\liminf_{t\to\infty}\big(\nu(tn)-t h(n)\big)\ \ge0. \tag{A}\label{test:A}
\end{align}
We call these the relative and absolute tests. A fixed bounded patch with an occupied level, paired with a top level at the distant endpoint, gives $\nu(tn)\le t h(n)+O(1)$. In particular \eqref{test:R} is a test of equality of slopes.

\begin{theorem}[Finite directional criterion]\label{thm:main}
Assume \eqref{eq:model}--\eqref{eq:edge} and $0\in\operatorname{int}K$. For a determining set $\cN$ the following two equivalences hold.
\begin{enumerate}
\item The relative test on $\cN$ is equivalent to the existence of a linear Hermitian $C$, a vector $b$ and a positive definite $Q$ such that, writing $Q(p,q)=p^{\mathsf T}Qq$ and $|p|_Q^2=Q(p,p)$,
\begin{equation}\label{eq:Cliff}
 \begin{split}
 A(p)&=(b\cdot p)I+C(p),\qquad
 \{C(p),C(q)\}=2Q(p,q)I,\\
 h(n)&= b\cdot n+|n|_Q,\qquad \gamma:=1-b^{\mathsf T}Q^{-1}b>0 .
 \end{split}
\end{equation}
Here $\{U,V\}=UV+VU$. Each nonzero $p$ gives two slopes of equal multiplicity.
\item The absolute test on $\cN$ is equivalent to \eqref{eq:Cliff} together with
\begin{equation}\label{eq:mass}
 \begin{split}
 H(p)&=(\mu+b\cdot x)I+C(x)+M,\qquad x=p+k_0,\\
 M&=M^*,\qquad \{C(p),M\}=0,\qquad
 |\mu|\le m_0\sqrt\gamma,\quad m_0^2=\lambda_{\min}(M^2).
 \end{split}
\end{equation}
The occupied projection equals the negative projection of $C(x)+M$ almost everywhere. For every transfer,
\begin{equation}\label{eq:exact}
 \nu(k)= b\cdot k+\sqrt{|k|_Q^2+4m_0^2}.
\end{equation}
All coefficients in \eqref{eq:Cliff} and \eqref{eq:mass} are unique given the pencil in its specified coordinates.
\item The determining condition is necessary for either equivalence to hold for all finite fibres. Among spanning sets of $d+1$ rays, precisely those whose sole relation has at most one coefficient of one sign are determining, ignoring zeros. No deterministic choice of at most $d$ rays suffices, even adaptively, given the entire front and all positive scales on each queried ray.
\end{enumerate}
\end{theorem}

Thus four oriented transfers suffice in three dimensions, for instance along $e_1,-e_1,e_2,e_3$, each probed at large scales. We count directions, allowing arbitrary internal momentum and every charge-preserving interband transition in \eqref{eq:edge}. The corresponding forward cone is
\[
 (\dd x-b\,\dd s)^{\mathsf T}Q^{-1}(\dd x-b\,\dd s)\le \dd s^2,\qquad \dd s\ge0 .
\]
In $x'=Q^{-1/2}(x-bs)$ its speed is one. Neither a length standard nor a time standard is inferred by this change of coordinates.

\subsection{Further results and context}

Section~\ref{sec:proof} recovers missing spectral projections from relations among the measured front values. For example, in three dimensions the three positive axes and their sum suffice. The four directions $(\pm1,0,1),(0,\pm1,1)$ fail, although they span the space. Section~\ref{sec:obs} replaces support edges by integrals of spectral weight. Section~\ref{sec:precision} shows why four rays suffice for identification in three dimensions while nine are needed for linear stability in the one-scale experiment. Sections~\ref{sec:dimension} and \ref{sec:vac} treat the additional crossing and static measurements separately.

Bros and Epstein \cite{BE} derive restrictions on dispersion laws from microcausality and positivity in all Lorentz frames. Kuckert \cite{Kuckert} relates moving-frame energy tests to passivity. Here the comparison is restricted to a free finite-fibre model, and the set of admissible velocities is itself to be determined. The forward particle--hole problem for a prescribed gapped Dirac law has been studied in particular for graphene \cite{Pyat}. For tilted cones, see also \cite{NKS}. Our inverse problem starts before either the metric or a Dirac law has been specified. We use all internal transitions with the same conserved charge. The support of an individual density response can be smaller. In relativistic localization, Castrigiano \cite{Ca} classifies causal systems under special-relativistic assumptions with restrictions on mass and spinor dimension. Here neither a spacetime symmetry group nor irreducibility enters the inverse argument. The spectral comparison across different summands is essential.

The relation between Weyl stability and spatial dimension has a long history \cite{NR,FN}. The additional issue here is to enforce a single cone on the other branches as well, with the crossing multiplicity initially unknown. Our last problem is related to Hamiltonian reconstruction from an eigenstate \cite{QR} or from correlations \cite{JM}. The equal-time data in this paper are matrix-valued vacuum projections at a prescribed list of momenta. We give worst-case counts under explicit structural hypotheses.

The starting point is the opposite-basis comparison and the asymptotic vacuum inverse in \cite[\S\S1564--1568]{RD}. We give self-contained arguments. The main extensions are the criterion for arbitrary ray sets, the distinction between exact and linearly stable recovery, and reconstruction from regular finite samples. All rigidity claims refer to the specified class of pencils. A common characteristic cone alone does not imply Lorentz invariance of the full dynamics.

\section{From directional thresholds to a matrix identity}\label{sec:proof}

For a projection $P$ write $T_P=PTP|_{\ran P}$. We use the following elementary perturbation fact. If $P$ is the top eigenspace of $D=D^*$ at $\lambda$, separated from the rest by $g>0$, the cluster of $sD+T$ at $s\lambda$, $s>0$, has energies
\begin{equation}\label{eq:pert}
 s\lambda+\spec(T_P)+O(\|T\|^2/(sg))
 \qquad (sg>4\|T\|).
\end{equation}
Indeed, for a cluster eigenvalue the distance to the complementary diagonal block is at least $sg-2\|T\|$. Eliminating that block adds a positive correction of norm at most $\|T\|^2/(sg-2\|T\|)$ to the top block. The ordered bounds follow from inertia of the Schur complement. For the $i$th eigenvalue in increasing order test at $s\lambda+\lambda_i(T_P)$ and at this value plus the error bound. At the latter point the estimate for the complementary resolvent is still valid since the test value has only increased. In particular the smallest member is no larger than the lowest compressed value plus this bound. One can test this last assertion directly at that proposed upper bound, where the complementary block is negative after subtracting the test value and the Schur complement has a nonpositive direction. For a bottom cluster change the sign of the matrix.

\subsection{What a single orientation sees}

For the rest of the exact argument assume that $\cN$ is determining. Let $P_n$ denote the top projection of $A(n)$. For the absolute test at $n$ introduce the pair of inequalities
\begin{equation}\label{eq:squeeze}
 f(q)\le\lambda_{\min}(H(q)_{P_n}),\qquad
 e(q)\ge\lambda_{\max}(H(q)_{P_n})\qquad\text{a.e. }q .
\end{equation}

\begin{lemma}\label{lem:one}
At each tested orientation $n$, the relative test implies
\begin{equation}\label{eq:oneside}
 A(p)_{P_n}=(u_n\cdot p)I,\qquad
 \lambda\in\spec A(p),\ \lambda>0\ \Longrightarrow\
                    \lambda\ge u_n\cdot p .
\end{equation}
Here $u_n\in K$ and $u_n\cdot n=h(n)$. The absolute test at $n$ implies \eqref{eq:squeeze}. Conversely \eqref{eq:squeeze} alone implies \eqref{eq:oneside} and scalarity of $B_{P_n}$.
\end{lemma}
\begin{proof}
For any $p$ and $\lambda>0$ in $\spec A(p)$, use the empty level at $t\rho p$ issuing from $\rho\lambda$ after division by $t$, and the highest member of the filled cluster issuing from $-h(n)$ at $t(\rho p-n)$. The signs are strict for fixed small $\rho>0$ and large $t$. Thus continuity permits these particular momenta in the essential infimum. Letting $t$ grow and using \eqref{eq:pert} gives
\[
 h(n)\le \rho\lambda+h(n)-\rho\lambda_{\max}(A(p)_{P_n})+O_p(\rho^2).
\]
Hence $\lambda\ge\lambda_{\max}(A(p)_{P_n})$. Apply this with $p=n+\rho z$ to the smallest member of the top cluster. By \eqref{eq:pert}, the minimum and maximum of $A(z)_{P_n}$ agree upon division by $\rho$ and passage to the limit. This proves \eqref{eq:oneside}. Each unit vector in $\ran P_n$ has expectation vector $u_n$, proving the assertions about $K$.

For the absolute test, hold $q$ fixed and use the lowest distant empty level in the top cluster at $q+tn$, then the highest distant filled level in the same projection at $q-tn$. Subtract the leading energies using \eqref{eq:pert}. Intersecting the sets of full measure along an integer sequence gives \eqref{eq:squeeze}.

Finally, given \eqref{eq:squeeze}, use the filled cluster at $q=-Rn+z$ with $R$ large. Its highest member is at most $-Rh(n)+\lambda_{\min}(H(z)_{P_n})$ by the first inequality. The cluster stays strictly negative on a neighbourhood, so the inequality holds at the stated point by continuity of that member. Formula~\eqref{eq:pert} gives scalarity of $H(z)_{P_n}$ on taking $R\to\infty$. Subtract the value at zero. To get the positive eigenvalue bound use the second inequality at $q=Rp$, on the strict positive cluster, and divide by $R$.
\end{proof}

There is a further consequence of comparing two directions. Write $P_i=P_{n_i}$, $u_i=u_{n_i}$ and $h_i=h(n_i)$. Under either the relative tests or the inequalities \eqref{eq:squeeze} we have
\begin{equation}\label{eq:mixed}
             u_i\cdot p>0>u_j\cdot p\quad\Longrightarrow\quad 0\notin\spec A(p).
\end{equation}
Indeed, a zero slope gives a bounded level at $q=t\rho p+z$ for $|z|<1$. If empty, compare it to the highest member of the filled cluster at $q-tn_i$. If filled, compare it to the lowest member of the empty cluster at $q+tn_j$. By \eqref{eq:pert} the respective deficits from the front are at least $t\rho\,u_i\cdot p$ and $-t\rho\,u_j\cdot p$, up to $O_p(t\rho^2+1)$. Fix a small $\rho>0$. The two relative lower bounds, with any fixed small tolerance after division by $t$, hold almost everywhere simultaneously at each sufficiently large scale. This contradicts the alternative throughout the ball. Under \eqref{eq:squeeze} compare the bounded level directly with the two compressed values at $q$.

\subsection{How the top projections constrain one another}

\begin{lemma}\label{lem:rank}
For a determining $\cN$, conditions \eqref{eq:oneside} and \eqref{eq:mixed} imply that each $A(n_i)$ has just two eigenvalues of multiplicity $r/2$. Both diagonal compressions of $A(p)$ in this splitting are scalar for every $p$.
\end{lemma}
\begin{proof}
\textbf{Ranks.}
Set $E_i=I-P_i$, $L_i=h_iI-A(n_i)$ and $d_{ji}=h_i-u_j\cdot n_i$. We have
\[
        L_i\ge0,\qquad \ker L_i=\ran P_i,\qquad P_jL_iP_j=d_{ji}P_j.
\]
If $d_{ji}=0$, then $\ran P_j\subset\ran P_i$ and hence $u_j=u_i$ by compression. Equal support points give equal projections by the two inclusions.

On $\Omega=\{p:\max_i u_i\cdot p>0\}$ the positive rank is locally constant by \eqref{eq:oneside}. At $n_i$ it is exactly $\rank P_i$. If the $u_i$ do not all lie on one line through zero, the union of their positive half-spaces is connected. Two nonopposite half-spaces meet, and an opposite pair can be joined through a nonparallel one. There is a $p$ with both signs among $u_i\cdot p$. By \eqref{eq:mixed} the ranks at $p,-p$ sum to $r$. They are equal, so each tested rank is $r/2$.

If they all lie on a line through zero, they have at most two values, since they are boundary points of a convex body with zero in its interior. A single value $u$ would give a common projection $P$ on which $A(p)$ acts as $u\cdot p$ for every $p$, by spanning. Take a unit $p$ with $0<u\cdot p<\min_{|z|=1}h(z)$. The top level adds a positive direction to $\ran P$, contradicting constancy on this half-space. For two opposite groups the ranks of any two projections in different groups are complementary, by \eqref{eq:mixed} and constancy on each half-space.

In both cases, for $u_i\ne u_j$, $U=E_i|_{\ran P_j}$ is square between its source and $\ran E_i$. From $U^*(L_i)_{E_i}U=d_{ji}I$ it is invertible and
\begin{equation}\label{eq:inverseblock}
             (L_i)_{E_i}=d_{ji}\big((P_j)_{E_i}\big)^{-1}.
\end{equation}
Two equal support points would have equal projections and, by comparison with any different group, proportional $L_i$ with positive ratio. This forces a nonzero scalar direction of $A$ since the rays are distinct, contrary to interiority. Thus all points are distinct. A determining set has at least $d+1$ members since on a basis one can fit a linear functional to any given values. This rules out the collinear case.

\paragraph{Normalized defects.}
Let $l=r/2$, $g_i=\tr L_i/l$, $T_i=L_i/g_i$, $D_i=(T_i)_{E_i}$ and $c_{ji}=d_{ji}/g_i$. For $i\ne j$ put $Y=E_j|_{\ran E_i}$ with target $\ran E_j$. By \eqref{eq:inverseblock},
\[
         D_i=c_{ji}(I-Y^*Y)^{-1},\qquad
         D_j=c_{ij}(I-YY^*)^{-1}.
\]
The two inverses have equal trace and $\tr D_i=\tr D_j=l$, so $c_{ji}=c_{ij}$. Thus $YD_i=D_jY$. Extending back to the fibre gives, also for $i=j$ with $c_{ii}=0$,
\begin{equation}\label{eq:projection}
 E_jT_i=T_jE_i,\qquad E_jT_iE_j=T_j-c_{ji}E_j,\qquad
 P_jT_iP_j=c_{ji}P_j .
\end{equation}
In particular $\tr(T_i T_j)=\tr T_j^2-lc_{ji}$, so $\tr T_i^2$ is independent of $i$.

\paragraph{A linear relation.}
If $h_i=w_0\cdot n_i$ on the list, then the $g_i$ also depend linearly on $n_i$. The quadratic form
\begin{equation}\label{eq:auxG}
       G(p,p)=\tr\!\left[\big((w_0\cdot p)I-A(p)\big)^2\right]/\tr(T_1^2)
\end{equation}
is positive definite by interiority and satisfies $|n_i|_G=g_i$, contradicting the design. Thus a relation $\sum_i a_i n_i=0$ exists with $H_*=\sum_i a_i h_i\ne0$. We get
\[
           \sum_i a_i g_i T_i=H_* I,\qquad \sum_i a_i g_i=2H_* .
\]
Compressing first to $P_j$ gives $\sum_i a_i g_i c_{ji}=H_*$. Compressing to $E_j$ now gives $2H_* T_j-H_* E_j=H_* E_j$, hence $T_j=E_j$. Thus $A(n_j)=h_jI-g_jE_j$. The last two identities of \eqref{eq:projection} give scalar diagonal compressions of every $A(n_i)$ in this splitting. Spanning proves the lemma.
\end{proof}

The appearance of scalar compressions is related to isoclinic subspaces \cite{FGI}. Here the relations are first obtained for positive matrices supported on the subspaces. Neither a common angle nor a tight frame is assumed.

\subsection{Determination of the pencil}

\begin{proof}[Proof of Theorem~\ref{thm:main}, parts 1 and 2]
Set $b\cdot p=\tr A(p)/r$, $C(p)=A(p)-(b\cdot p)I$. By Lemmas~\ref{lem:one} and \ref{lem:rank}, $C(n_j)$ has opposite roots $\pm r_j$ with $r_j>0$, and the two compressions of $C(p)$ to these eigenspaces are scalar. Their traces sum to zero and the dimensions agree, so the scalars are opposite. Multiplying in blocks gives
\[
 \{C(n_j),C(p)\}=2Q(n_j,p)I,\qquad
 Q(z,p)=r^{-1}\tr(C(z)C(p)).
\]
Linearity extends this to all directions. No nonzero $p$ has scalar $A(p)$, so $Q>0$. The roots of $C(p)$ have equal multiplicities by its trace. The support function follows, and minimizing $b\cdot p$ on $|p|_Q=1$ gives $\gamma>0$.

Conversely, in \eqref{eq:Cliff} the two signs are interchanged by an invertible $C(z)$ with $Q(z,p)=0$ and $z\ne0$. Outside a fixed ball $B$ perturbs the two clusters without changing their signs. On the ball enlarge the constant in the estimates
\[
 e(p)\ge b\cdot p+|p|_Q-O(1),\qquad
 f(p)\le b\cdot p-|p|_Q+O(1).
\]
The triangle inequality now gives \eqref{test:R} in every direction.

Under \eqref{test:A}, the compression of $B$ to every $P_i$ is scalar by Lemma~\ref{lem:one}. With $a=\tr B/r$ define
\begin{equation}\label{eq:k}
 Q(p,k_0)=r^{-1}\tr(C(p)B),\quad
 M=B-aI-C(k_0),\quad \mu=a-b\cdot k_0 .
\end{equation}
Write $v_i=n_i/|n_i|_Q$, so $P_i=(I+C(v_i))/2$. The compression $P_i M P_i$ is scalar on its range and has trace zero by \eqref{eq:k}, so it vanishes. To see why the missing sign is also fixed, choose $j$ and split at $P_j$. The Clifford relations give
\[
 M=\begin{pmatrix}0&X\\X^*&D\end{pmatrix},\qquad
 C(v_i)=\begin{pmatrix}a_i I&Y_i\\Y_i^*&-a_i I\end{pmatrix},
       \qquad a_i=Q(v_i,v_j).
\]
The lower diagonal block of $4P_i M P_i$ is
\[
       (1-a_i)\big(Y_i^*X+X^*Y_i+(1-a_i)D\big)=0 .
\]
For $i\ne j$ the first factor is positive. At $i=j$ the parenthesis vanishes directly. It is affine in $v_i$, so the design forces it to vanish at zero, giving $D=0$. This works for every $j$, hence $M$ anticommutes with all $C(p)$. Conversely anticommutation implies both trace orthogonalities in \eqref{eq:k}, which proves uniqueness.

Every eigenspace of $M^2$ reduces $C$ and $M$. On the space for $m^2$ the two sheets are
\begin{equation}\label{eq:roots}
              \mu+b\cdot x\ \pm\sqrt{|x|_Q^2+m^2}.
\end{equation}
For $x\ne0$ the two signs have equal multiplicity by the perpendicular interchange for $C(x)$ and by $\tr M=0$ on the block, the latter following by conjugation with $C(x)$. At $x=0$ use continuity. The inequalities \eqref{eq:squeeze} give for every $i$, almost everywhere,
\[
           f(p)\le\mu+b\cdot x+Q(v_i,x)\le e(p) .
\]
For $x\ne0$ a reversed occupation would require equality in the same signed Cauchy--Schwarz bound for every distinct $v_i$, which is impossible. The infimum of $b\cdot x+\sqrt{|x|_Q^2+m^2}$ is $m\sqrt\gamma$ by one-variable minimization along $-Q^{-1}b$ (at $b=0$ take $x=0$). This proves the offset bound. Conversely that bound gives the stated filling up to sets of measure zero, including at equality. For each fixed $k$ and almost every $q$, every allowed pair costs at least $b\cdot k$ plus the sum of the lengths of
$(Q^{1/2}(x+k),m_0)$ and $(-Q^{1/2}x,m_0)$. Equality in the infimum follows at $x=-k/2$ using the lightest block, with nearby regular momenta if necessary. This proves \eqref{eq:exact} and \eqref{test:A}.

The argument for the absolute conclusion has in fact used only \eqref{eq:squeeze} on $\cN$. We use this observation in Section~\ref{sec:obs}.
\end{proof}

\subsection{Which directions suffice?}

\begin{proof}[Proof of Theorem~\ref{thm:main}, part 3]
Write $h_i=h(n_i)$. A spanning set of $d+1$ directions has just one relation $\sum_i a_i n_i=0$ up to scale. Write $p_+,p_-$ for the numbers of positive and negative coefficients. Then
\begin{equation}\label{eq:signs}
               \cN\text{ is determining}\quad\Longleftrightarrow\quad
                         \min(p_+,p_-)\le1 .
\end{equation}
If all nonzero coefficients have the same sign, applying $w$ rules out \eqref{eq:bad}. If one side has one term, applying $w$ would give equality in the triangle inequality for $|\cdot|_G$. Strict convexity and distinct orientations exclude it.

For the converse let both counts be at least two. In $\R^{d-1}$ take two centred regular simplices of unit vectors in orthogonal subspaces of dimensions $p_+-1$ and $p_--1$. Complete the list by an orthonormal basis of the remaining space for the zero coefficients. Lift each vector $z$ to $(c,\sqrt{1-c^2}\,z)$, with $0<c<1$. These vectors span $\R^d$, and the sole relation is the difference of the two simplex averages. Rescale each lift with $a_i\ne0$ by $1/(p_\pm|a_i|)$ on its respective side. The resulting list has the original relation and so is the image of the given directions by an invertible linear map $D$. Take $G=D^{\mathsf T}D$ and $w=D^{\mathsf T}e_1/c$.

We next construct the ambiguity for every failing set. Use a Euclidean Clifford map $\Gamma$ with $\Gamma(p)^2=|p|^2I$. Such maps exist in all dimensions, for example from the generators $Z^{\otimes(j-1)}\otimes X\otimes I^{\otimes(d-j)}$ with Pauli matrices $X,Z$. Start with two copies. If the tested space $V$ is proper, replace the second by $\Gamma(\Pi_Vp+c\Pi_{V^\perp}p)$, $0<c<1$. The full front stays Euclidean. Both energies in absolute value dominate $|\Pi_Vp|$, so the edge on $V$ stays Euclidean as well.

In case \eqref{eq:bad} change coordinates by $G^{1/2}$, transforming $w$ contragrediently, so $w\cdot n_i=|n_i|$. Replace the second copy by
\[
 b'\cdot p\,I+\Gamma((Q')^{1/2}p),\qquad b'=\delta w,\qquad
 Q'=(1-\delta)(I-\delta ww^{\mathsf T}),\qquad
 0<\delta<(1+|w|^2)^{-1}.
\]
The bound gives $Q'>b'b'^{\mathsf T}$. The identity
\[
 (|p|-\delta w\cdot p)^2-|p|_{Q'}^2
                  =\delta(|p|-w\cdot p)^2
\]
shows that the new front lies inside the first and touches it at every tested normal. At each such normal both support functions have gradient $n_i/|n_i|$. This functional bounds every upper sheet from below and every lower sheet from above. Even cross-sector pairs cost at least $t|n_i|$, attained in the first sector. At the opposite normal the second support is strictly smaller. Thus two positive slopes occur there, violating \eqref{eq:Cliff}.

Finally, run any deterministic strategy of at most $d$ queries on the original double with Euclidean front, supplying the entire edge on each requested ray. If the resulting list spans, solve $w\cdot n_i=|n_i|$ on this basis with $G=I$. Otherwise use the proper-subspace construction. The new pencil gives the same full front and the same answers, hence the same queries by induction. This proves the adaptive lower bound.
\end{proof}

\begin{corollary}[Velocities preserving pair stability]\label{cor:body}
For a determining $\cN$ let $\cD=\{v:v\cdot k\le\nu(k)\text{ for every }k\}$. Then $\cD\subset K$. If the supports agree on $\cN$, or if the volumes agree, then $\cD=K$ and \eqref{eq:mass} holds.
\end{corollary}
\begin{proof}
The upper estimate before Theorem~\ref{thm:main} gives inclusion. Equality of support values implies \eqref{test:A}, and \eqref{eq:exact} gives the reverse inclusion. A proper closed convex subset of $K$ misses a cap of positive volume.
\end{proof}

\section{Access through neutral observables}\label{sec:obs}

Throughout this section the tested set is determining. This section supplies two routes from observations to the hypotheses of Theorem~\ref{thm:main}. The first concerns the assumed affine law. The second concerns the availability of every pair entering the infimum.

\subsection{A shrinking propagation radius}

On $\cH=L^2(\R^d,\C^r)$ let $U(s)$ be a strongly continuous translation-invariant unitary group. In a faithful representation of the canonical anticommutation relations write $N(f)=c^*(f)c(f)$ for a unit mode. In the following proposition $d=1$ is allowed. The implication from finite speed to an affine generator has a direct precedent in Castrigiano and Leiseifer \cite[Theorems 10 and 11, Lemma 14]{CL}. We use their exponential-type and trace ideas. Our assumption allows a sequence of shrinking radii with no bound on their ratio to time.

\begin{proposition}\label{prop:support}
Suppose $s_j\ne0$, $s_j\to0$, $R_j\downarrow0$, and for all smooth compactly supported unit $f,g$,
\begin{equation}\label{eq:comm}
 [N(U(s_j)f),N(g)]=0
 \quad\text{if}\quad \dist(\supp f,\supp g)>R_j .
\end{equation}
Then $U(s)$ is multiplication in Fourier space by $\exp(-\ii sH(p))$ with $H$ as in \eqref{eq:model}. For $s>0$ the closed convex hull of the spatial support of its matrix convolution kernel is $sK$.
\end{proposition}
\begin{proof}
On the two-mode algebra the commutator norm is $a\sqrt{1-a^2}$, where $a=|\langle U(s_j)f,g\rangle|$, by the rank-one projection calculation on the one-particle subspace. If $a=1$, replace $g$ by its normalized sum with a distant orthogonal test function in the same exterior region. The resulting overlap is $1/\sqrt2$, a contradiction. Thus the exterior overlaps vanish. Taking compact approximate identities in each internal direction shows that the inverse Fourier kernel at $s_j$ is supported in the closed ball of radius $R_j$.

By the spectral theorem the generator is a measurable Hermitian matrix multiplier $H(p)$ finite almost everywhere. Indeed its resolvent commutes with the characters of momentum and hence with their spectral projections. Applying it to the constant coordinate vectors on nested boxes identifies the matrix multiplier, which can be inverted almost everywhere by injectivity and dense range. Put $F_j=\exp(-\ii s_jH)$. Compact support gives entire representatives satisfying
\begin{equation}\label{eq:entire}
                  \|F_j(z)\|\le e^{R_j|\Im z|}.
\end{equation}
For completeness, the distributional Paley--Wiener theorem \cite{Hormander} first gives a polynomial factor. Restrict a scalar matrix element between unit vectors to $x+\zeta u$ for real $x$ and real unit $u$. On the upper half-plane multiply by $e^{\ii R_j\zeta}(1-\ii\epsilon\zeta)^{-m-1}$ with $m$ the polynomial degree. On the real boundary the modulus is at most one by unitarity and continuity, and on large semicircles the modified function tends to zero. Apply the maximum principle and let $\epsilon\downarrow0$. The lower half-plane gives the other sign. The same bound holds for the inverse, obtained by holomorphic reflection of the adjoint.

On complex compact sets $F_j\to I$ locally uniformly, by normality from \eqref{eq:entire} and convergence on a real set of full measure. Here and below uniqueness on a real set of positive measure inside a ball follows by one-variable uniqueness and Fubini, first on a smaller polydisc with positive-measure intersection. Choose a bounded real set of positive measure on which $\|H\|$ is bounded. On each complex ball large enough to contain this set, the holomorphic principal logarithms $\ii\log(F_j)/s_j$ exist for all sufficiently large $j$. They equal $H$ almost everywhere on the chosen set. Thus the logarithms after division coincide throughout the ball. Exhaustion yields an entire matrix $G$, equal to $H$ almost everywhere on real space since each finite value eventually lies on the principal branch.

At one fixed index, say $j=1$, the identities $e^{\mp\ii s_1G(z)}=F_1(z)^{\pm1}$ and \eqref{eq:entire} imply
$|\Im\lambda|\le R_1|\Im z|/|s_1|$ for every eigenvalue $\lambda$ of $G(z)$. Consequently $\Re\tr G(z)^2\ge-c|\Im z|^2$. On each line $z=\zeta u$ with $u$ real and unit, add $cL^2$ to this real part on $|\zeta|=L$. The resulting nonnegative function has every Fourier coefficient bounded by its mean $\Re\tr G(0)^2+cL^2$. For order $k\ge1$ the coefficient is $L^k/2$ times the corresponding Taylor coefficient of $\tr G(\zeta u)^2$. Letting $L\to\infty$ kills all orders above two. The remaining coefficients are bounded uniformly in $u$ by compactness. Real-axis Hermiticity now yields $\|H(p)\|\le C(1+|p|)$ almost everywhere.

It follows by dominated convergence that $\ii(F_j-I)/s_j\to H$ in tempered distributions. The inverse Fourier supports shrink to the origin. A distribution supported at one point is a finite sum of derivatives of its point mass, so $H$ is polynomial. Its growth makes it affine.

For the converse support computation, the Hermitian part of $-\ii H(p+\ii y)$ is $A(y)$. Differentiating a squared norm gives $\|e^{-\ii s H(p+\ii y)}\|\le e^{s h(y)}$ for $s>0$. Paley--Wiener gives support in $sK$. At $p+\ii y=\ii L n$, the maximum real part of the eigenvalues of $L A(n)-\ii B$ divided by $L$ tends to $h(n)$ by continuity of the roots. The spectral radius of the exponential therefore excludes any smaller convex support in direction $n$ by the same theorem. This proves the last assertion.
\end{proof}

The convex hull need not be filled by the kernel. An alternative readout of $K$ uses the initial velocity of the packet mean. Since $\ii[H(-\ii\nabla),x_j]=A_j$, packets with constant internal vector $z$ give $(z^*A_jz)_j$. Their convex hull has support $h$. This argument uses the full space of compact modes. A momentum-dependent restriction to a positive-energy subspace can destroy that premise. A fixed support radius at short times also fails to suffice. The matrix with zero diagonal and off-diagonal entries $e^{\pm\ii p\cdot a}$, $a\ne0$, squares to $I$. Its evolution has kernel supported in $\{0,a,-a\}$ at all times and its symbol is nonaffine.

\subsection{Which transitions have spectral weight?}

In a finite momentum box consider the centered transition
\[
 J_L(k)=\sum_q w_k(q)^{1/2} c^*(q+k)L c(q)
                -\left\langle\sum_q w_k(q)^{1/2} c^*(q+k)L c(q)\right\rangle I
\]
with an internal matrix $L$. Here $c(q)$ is the column of mode annihilators. One may measure both quadratures and their cross correlations. The scalar density alone carries spinor overlap factors, as in \cite{Wunsch}. For the sum over all matrix units the continuum spectral measure per unit volume at transfer $k$ is
\begin{equation}\label{eq:measure}
 S_k(\dd\omega)=\int\frac{\dd^dq}{(2\pi)^d}\,w_k(q)
 \sum_{\substack{E_i(q+k)\ge0\\ E_j(q)<0}}
                 \delta_{E_i(q+k)-E_j(q)}(\dd\omega).
\end{equation}
We take $w_k>0$ almost everywhere and integrable. For a smaller family $\cS$ of matrices insert the factor
\[
 W(v,z)=\sum_{L\in\cS}|v^*Lz|^2
\]
at each pair of unit eigenvectors. Formula~\eqref{eq:measure} also defines the continuum transfer fibre directly. A sharp momentum in infinite volume is understood in this sense.

\begin{proposition}\label{prop:visible}
The lower support endpoint of \eqref{eq:measure} is $\nu(k)$, with $+\infty$ for the zero measure. For a fixed pencil almost every single rank-one density $L=uu^*$, in spherical measure, gives the same endpoints for all $k$. Uniform positivity of $W$ for \emph{all} unit pairs is possible with $2r-1$ rank-one densities and impossible with fewer rank-one densities.
\end{proposition}
\begin{proof}
Acting on the filled vector, a centered bilinear creates exactly an empty particle and a hole. Distinct ordered pairs are orthogonal even at coincident energy. Summing the squared matrix elements over all matrix units gives one. In the continuum the pair norm is integrated in both momenta and the change of variables to $q,k$ has unit Jacobian. Positive mass below a strict level is equivalent to a positive-measure set of allowed pairs below it.

Choose a measurable orthonormal eigenframe. For Haar-almost every unit $u$, every eigenvector of this chosen frame has nonzero inner product with $u$ at almost every $q$, by Fubini on nested boxes. For each $k$ remove this same exceptional set and its translate. This proves the simultaneous assertion without an uncountable union of null sets.

Choose $2r-1$ unit vectors such that every $r$ span, for instance normalized Vandermonde columns at distinct real nodes. Each member of a unit pair annihilates at most $r-1$ of the vectors, so some density sees both. Compactness gives a uniform positive lower bound. For at most $2r-2$ densities partition the vectors into two sets of size at most $r-1$ and take a perpendicular vector for each set. The argument also works with separate left and right vectors for general rank-one matrices.
\end{proof}

The uniform count concerns visibility of every pair. It is related to the product-vector obstruction in \cite{Parthasarathy}. There is no uniform lower bound here on the volume of momenta contributing near an edge.

\subsection{A bounded test using both endpoints}

Choose $w$ continuous, strictly positive and integrable, and set
\begin{equation}\label{eq:weight}
 w_k(q)=w(q)+w(q+k),\qquad
 D_t(n)=\int \min\{1,(t h(n)-\omega)_+\}\,S_{tn}(\dd\omega).
\end{equation}
We use all matrix units or any fixed family with $\inf W>0$. The total mass is bounded independently of $k$. For each fixed bounded continuous filter the integral against $S_k$ is continuous in $k$. Indeed, for the first window truncate $q$ using the integrable tail, then on compact energy ranges approximate the filter of the energy difference by finite sums of products of continuous functions of the two energies. With the occupancy factors included the resulting terms are integrals of $a(q)b(q+k)$ with $a\in L^1$, $b\in L^\infty$. Translate $a$ to get continuity. For the second window exchange endpoints. Matrix elements are handled entry by entry. This also specifies the measured fibre by narrowing the transfer resolution at each fixed $k$.

\begin{theorem}[Integrated test]\label{thm:weak}
Condition \eqref{eq:mass} together with \eqref{eq:Cliff} is equivalent to
\begin{equation}\label{eq:weak}
                 \liminf_{t\to\infty}\sum_{n\in\cN}D_t(n)=0 .
\end{equation}
In this case every $D_t(n)$ vanishes, even in untested directions.
\end{theorem}
\begin{proof}
The last assertion follows from \eqref{eq:exact}. Conversely take a common sequence along which the sum tends to zero.
At fixed $q$ test the lowest far empty member at $q+tn$ against each filled level at $q$. Formula~\eqref{eq:pert} and Fatou's lemma applied with weight $w(q)$ give the first inequality of \eqref{eq:squeeze}. A strict violation on a positive-measure set would give a positive integrated deficit. For the other inequality fix the empty endpoint $q$ and use the highest far filled member from the same cluster at $q-tn$. The second window gives the required weight. The last observation in the proof of Theorem~\ref{thm:main} completes the argument.
\end{proof}

For a fixed pencil, \eqref{eq:weak} also works with almost every single rank-one density. To see this, at each near endpoint $q$ use the spectral subspaces of $H(q)$ and, for every tested $n$, those of $H(q)_{P_n}$ inside $\ran P_n$. Almost every $u$ has nonzero projection onto all these nonzero spaces for almost every $q$, by Fubini as in Proposition~\ref{prop:visible}. At the far endpoint the total projection of a cluster after resolving its distinct order-one energies converges to the corresponding compressed spectral projection. Indeed, subtract the leading scalar and integrate the resolvent around a small circle separating that compressed eigenvalue. The complementary inverse is $O_q(1/t)$ and the Schur complement converges to the compressed resolvent denominator. Summing transition weights over a whole pair of such spaces gives the product of the squared projection lengths of $u$. This has positive limit at each relevant $q$. Fatou's argument thus still excludes any positive-measure violation. This conclusion is pointwise in the pencil and supplies no uniform weight bound.

Both windows matter for this formulation. With $H(p)=\Gamma(p)+\mu I$, $\mu>0$, the negative sheet becomes empty for $|p|<\mu$. A pair costing less than $|k|$ must have its empty endpoint in that ball. Thus a lone weight $w(q)$ makes the deficit tend to zero by integrability, although \eqref{eq:mass} fails. Reversing the shift defeats a lone $w(q+k)$. In practice the filter in \eqref{eq:weight} is Lipschitz, but an error in the front is multiplied by $t$. The test is asymptotic and does not eliminate the need for calibration.

\section{What finite precision resolves}\label{sec:precision}

Two experimental decisions affect the error. One is how many directions to test. The other is whether to resolve the edge itself or integrate the weight below the front. We use Euclidean unit directions in a fixed determining set $\cN$ and assume
\[
              \kappa |p|\le h(p)\le L|p|,\qquad 0<\kappa<L .
\]
Thus $\|A(p)\|\le L|p|$. Use operator norm throughout and put $\|A\|_*=\sup_{|p|=1}\|A(p)\|$. At one transfer scale $t>0$ define
\begin{equation}\label{eq:eta}
 \epsilon=\max_{n\in\cN}\big(h(n)-\nu(tn)/t\big)_+,\qquad
 \beta=\|B\|/t,\qquad \eta=\epsilon+\beta^2 .
\end{equation}
For $0<R\le t$ an alternative statistic uses all matrix units. With $\omega_{ij}=E_i(q+tn)-E_j(q)$ and the prime restricted to the occupations of \eqref{eq:measure}, put
\begin{equation}\label{eq:aperture}
 \mathcal I_{R,t}=\sum_{n\in\cN}\int
 \big(\one_{|q|\le3R}+\one_{|q+tn|\le3R}\big)
 \sum_{i,j}' \min\{1,(th(n)-\omega_{ij})_+/R\}\,\frac{\dd^dq}{R^d}.
\end{equation}
The sum is unnormalized in the fibre. The radius $R$ determines the energy unit as well as the size of the two momentum windows.

\subsection{One-scale estimates}

\begin{theorem}[Stability and the number of directions]\label{thm:stable}
The following estimates hold for sufficiently small error parameters, with constants depending only on $\cN,\kappa,L,d$. In each case there is an exact $\widehat A$ satisfying \eqref{eq:Cliff} on the same fibre, preserving all common reductions of the $A_j$.
\begin{enumerate}
\item For edge data one can also choose $\widehat B$ so that the full pencil satisfies \eqref{eq:mass}, with
\begin{equation}\label{eq:bound}
 \|A-\widehat A\|_*\le C\sqrt\eta,\qquad
 \|B-\widehat B\|\le Ct\eta .
\end{equation}
Here smallness of $\eta$ alone suffices.
\item For integrated data one can again achieve \eqref{eq:mass}, with
\begin{equation}\label{eq:intbound}
 \begin{split}
 \|A-\widehat A\|_*&\le C\left(\mathcal I_{R,t}^{1/(d+1)}+\|B\|/R\right),\\
 \|B-\widehat B\|&\le C\left(R\mathcal I_{R,t}^{1/(d+1)}+\|B\|^2/R\right).
 \end{split}
\end{equation}
Here $\mathcal I_{R,t}^{1/(d+1)}+\|B\|/R$ must be small. For $w(q)=\exp(-|q|^2)$ in \eqref{eq:weight}, all matrix units and $\|B\|\le M_*$, put $D=\sum_nD_t(n)$. For large $t$ and small $D$,
\begin{equation}\label{eq:gaussian}
 \|A-\widehat A\|_*+\|B-\widehat B\|
 \le C_{M_*}\big(t^{-1}+(\log(1/D))^{-1/2}\big)
\end{equation}
with the second term zero at $D=0$, and with \eqref{eq:mass} for the corrected pencil.
\item The stronger principal estimate $\|A-\widehat A\|_*\le C\eta$ holds for
\begin{equation}\label{eq:extra}
             \{\pm e_i:1\le i\le d\}\ \cup\
       \{(e_i+e_j)/\sqrt2:1\le i<j\le d\}.
\end{equation}
No smaller fixed set gives that estimate in general. In fact below $d(d+3)/2$ directions no uniform power of $\eta$ greater than $1/2$ works.
\end{enumerate}
The powers in \eqref{eq:bound}--\eqref{eq:gaussian} are sharp in general, with $R=t$ for the integrated power.
\end{theorem}

\begin{proof}
\textbf{A common scale for both kinds of data.}
For an edge use $R=t$. In units $y=q/R$ write $\lambda=t/R\ge1$, $B_*=B/R$, $\beta_*=\|B_*\|$, and
\[
 \theta=\begin{cases}
     \sqrt\eta &\text{for the edge},\\
     \mathcal I_{R,t}^{1/(d+1)}+\beta_* &\text{for the integral}.
 \end{cases}
\]
A deficit is now measured from $\lambda h_i$ in these energy units. For edges it is at most $\epsilon$ almost everywhere. For integrals, on any region where either endpoint has norm at most three, a deficit $\ge a>0$ on volume $v$ costs at least $v\min(1,a)$. We first prove $\|A-\widehat A\|_*=O(\theta)$.

Let $P_i$ now project onto all eigenvalues of $A(n_i)$ above $h_i/2$. Uniformly as $\theta\to0$, this cluster lies within $o(1)$ of $h_i$ and the remaining eigenvalues are $\le o(1)$. Indeed an eigenvalue separated by a fixed positive distance from both zero and $h_i$ in $(0,h_i)$ would give a strict empty level at $y+\lambda n_i$ for all $y$ in a small fixed annulus about zero. There is a filled level at $y$ by the lower speed bound. Weyl's inequality gives a fixed positive deficit on the annulus for sufficiently small outer radius and $\beta_*$. This contradicts either measurement. In particular the cluster gap is eventually at least $\kappa/2$.

\paragraph{Transverse variation.}
Use $y=-s n_i+z$, $1/3\le s\le2/3$, $z\perp n_i$, with $|z|$ small. Put $Z=A(z)+B_*$. The top cluster at the final endpoint is strictly positive, and the corresponding bottom cluster at the initial endpoint is strictly negative. By the same Schur bound as in \eqref{eq:pert}, the lowest final and highest initial energies in those clusters differ by at most
\[
        \lambda h_i-\diam\spec Z_{P_i}+C(|z|+\beta_*)^2 .
\]
Indeed the compressed leading matrices are bounded above by $(\lambda-s)h_iI$ and below by $-s h_iI$, respectively. Bounding the complementary resolvents uses only the gap to the other cluster, with no rounding of the high eigenvalues. In particular the error is uniform in $\lambda$.

Let $\delta$ be the maximum of the seminorm $z\mapsto\diam\spec A(z)_{P_i}$ on the transverse unit sphere. On a cap of fixed relative size it is at least $\delta/2$ by its triangle inequality. At one of $z,-z$ the diameter with $B_*$ included is at least the diameter without it. If $\beta_*$ is smaller than a sufficiently small multiple of $\delta$, choose $c\delta\le |z|\le 2c\delta$ on this cap and its opposite, with $c>0$ sufficiently small depending on the coefficient bounds. On at least half this tube the deficit is $\ge c'\delta^2$. Its volume is bounded below by a constant times $\delta^{d-1}$, including when $d=2$. Thus $\delta=O(\theta)$.

Write $\Delta_i=h_i-\lambda_{\min}(A(n_i)_{P_i})$. Using the same unit vector for this minimum at both endpoints gives a deficit at least
\begin{equation}\label{eq:spread}
                   \lambda\Delta_i-C(|z|+\beta_*)^2 .
\end{equation}
The two first-order expectations of $Z$ cancel. For the edge pass to $z=0$ by continuity to get $\Delta_i=O(\eta)$. For the integral, if $\Delta_i$ dominates $\beta_*^2$ by a sufficiently large factor, integrating on $|z|\le c\sqrt{\Delta_i}$ gives $\mathcal I_{R,t}\ge c'\Delta_i^{(d+1)/2}$. Thus in either case $\Delta_i=O(\theta^2)$. Taking $u_i$ from any top unit eigenvector, we have
\begin{equation}\label{eq:near}
  A(p)_{P_i}=(u_i\cdot p)I+O(\theta|p|),\qquad
                       \|(h_iI-A(n_i))P_i\|=O(\theta^2).
\end{equation}

\paragraph{Recovering ranks uniformly in the fibre dimension.}
We give the compactness details since a weakly populated extra branch could escape a normalized trace estimate. Take any sequence with $\theta\to0$, allowing $r$ to vary. By equicontinuity take limits of $h$ on the sphere and of all $u_i$, denoted by bars. The limiting support points belong to the boundary of a body containing the $\kappa$-ball. Write $m(p)=\max_i\bar u_i\cdot p$.

For $p$ with $m(p)>0$ no sequence of eigenvalues of $A(p)$ can converge to a point in $(0,m(p))$. Indeed use a final momentum $\rho p$ with $\rho>0$ small and fixed and initial momentum $\rho p-\lambda n_i$ for a maximizing $i$. A positive level converging in scaled energy to $\rho a$ with $0<a<m(p)$ pairs with a filled level at least
\[
 -\lambda h_i+\rho\,u_i\cdot p-O_p(\rho^2+\rho\theta+\beta_*) .
\]
This is the unrounded Schur lower bound just used. The deficit persists on a fixed ball by Weyl's inequality. If the limiting functionals have both strict signs at $p$, eigenvalues tending to zero are excluded by the two comparisons of \eqref{eq:mixed} on the same ball about $\rho p$. Here the near-zero level may change occupation. At each point one of the two deficits has a fixed positive lower bound, and the two windows cover the respective near endpoints. These arguments apply also along $p_k\to p$ by norm continuity.

On any compact path in $\{m>0\}$ the rank above a fixed sufficiently small positive cut is therefore constant eventually. Indeed take a cut below half the minimum of $m$ on the path and use compactness to exclude a whole interval about it. At the sampled endpoints this counts precisely $P_i$. At a mixed-sign point the cuts can be chosen small enough that the ranks there and at its negative sum to $r$. The connectedness argument of Lemma~\ref{lem:rank} now gives half ranks in the noncollinear case and complementary ranks between opposite groups in the collinear case.

A single limiting support point is impossible. In this case $P_jL_iP_j=o(1)$ for all $i,j$ with $L_i=h_iI-A(n_i)$. The complementary gaps imply $\|(I-P_i)P_j\|=o(1)$ and, interchanging indices, $\|P_i-P_j\|=o(1)$. Hence $A(p)$ acts on $\ran P_1$ as $(\bar u_1\cdot p)I$ up to $o(1)$, including leakage, by spanning. At a unit $p$ with $0<\bar u_1\cdot p<\kappa/2$, this gives at least $\rank P_1$ eigenvalues close to that value, by deleting the small off-diagonal blocks. An additional top value $\ge\kappa$ contradicts the path count.

For distinct limiting points $d_{ji}=h_i-u_j\cdot n_i$ stays bounded below. Otherwise $\|E_iP_j\|\to0$ by the gap, and expectations of top vectors from $P_j$ on all $A(p)$ tend to $\bar u_i\cdot p$ by \eqref{eq:near}. Thus the limiting points would coincide. For such distinct groups $E_i|_{\ran P_j}$ is square as before and
\[
      U^*(L_i)_{E_i}U=d_{ji}I+O(\theta)
\]
by \eqref{eq:near}. This gives uniform invertibility along the subsequence, since $L_i$ is bounded. Formula~\eqref{eq:inverseblock} holds up to $O(\theta)$. If two limiting points coincide, their projections differ by $o(1)$ as above. Comparison to a different group makes their $L_i$ proportional up to $o(1)$, by the inverse formula with inverses on the moving ranges (extend the compressed projection by the identity on the complement). The proportionality factors have positive finite limits. This contradicts the lower half-width $\kappa|p|$ in the direction of the corresponding difference of rays. We conclude that all limiting points are distinct and all ranks eventually equal $l=r/2$.

\paragraph{From normalized traces to operator norm.}
Use $g_i,T_i,c_{ji}$ as in Lemma~\ref{lem:rank}. The $g_i$ are bounded above and away from zero. Equations \eqref{eq:projection} hold up to $O(\theta)$ in norm. Indeed $T_i$ on $P_i$ is $O(\theta^2)$, the two inverses in the proof of that lemma are bounded, and taking traces divided by $l$ gives $c_{ji}=c_{ij}+O(\theta)$. The intertwining then follows by multiplication. In particular $\tr(T_i^2)/l$ agree to $O(\theta)$.

Suppose $\bar h_i=w_0\cdot n_i$. Pass to limits of $g_i$ and of the forms in \eqref{eq:auxG}. The limiting form $G$ is nonnegative and $|n_i|_G=\bar g_i$ are values of a linear functional, since $g_i=2(h_i-\tr A(n_i)/r)$. We must rule out a kernel when $r$ is unbounded. For $p=\sum a_i n_i$ in the kernel put
\[
   y_i=a_i g_i,\qquad T=\sum_i y_i T_i,\qquad Z=\sum_i y_i E_i .
\]
We have $\tr(T^2)/l\to0$, so $\sum y_i=\tr T/l=o(1)$. By \eqref{eq:projection} the compression to $P_j$ is scalar up to $o(1)$, and the scalar tends to zero by the normalized trace bound on $T^2$. The compression to $E_j$ is also $o(1)$ since it equals $(\sum_i y_i)T_j-(\sum_i y_i c_{ji})E_j+o(1)$. Thus $\{T,E_j\}=T+o(1)$ and $\{T,Z\}=o(1)$. Taking adjoints in the first identity of \eqref{eq:projection} gives $TE_j=ZT_j+o(1)$. Summing with weights $y_j$ yields $TZ=ZT+o(1)$, so $TZ=o(1)$. It follows that $T^2 E_j=o(1)$ and then $T^3=o(1)$ since $E_jT_j=T_j+o(1)$. Self-adjointness gives $\|T\|\to0$, whereas $T=(\sum a_i h_i)I-A(p)$ has norm at least $\kappa|p|$. This proves $G>0$, contradicting \eqref{eq:bad} for a determining set.

Consequently a unit relation among the $n_i$ has $|\sum_i a_i h_i|$ bounded below. All positive margins just obtained are uniform for small $\theta$, since a sequence violating any of them would have a subsequence as above. Applying the last two compressions of Lemma~\ref{lem:rank} with errors yields $T_j=E_j+O(\theta)$. With $b\cdot p=\tr A(p)/r$, $F(p)=A(p)-(b\cdot p)I$, this means
\[
 F(n_i)=\tfrac12g_i(2P_i-I)+O(\theta).
\]
Both diagonal blocks of $F(p)$ in this splitting are scalar to $O(\theta|p|)$ by \eqref{eq:projection} and spanning. Their normalized traces are opposite. Multiplying, then extending by linearity in the first argument, gives
\begin{equation}\label{eq:almost}
 \|F(p)^2-Q(p,p)I\|\le C\theta|p|^2,\qquad Q(p,p)=\tr(F(p)^2)/r .
\end{equation}
Since $\|F(p)\|\ge\kappa|p|$, $Q$ is uniformly positive definite and bounded above.

Correcting approximate matrix relations has a long history in stability theory \cite[\S1]{GH}. The inverse step here is the deduction of \eqref{eq:almost} from spectral data. For completeness we give the elementary correction for Clifford generators. Set $G_j=F(Q^{-1/2}e_j)$. Their squares are within $O(\theta)$ of $I$, and distinct anticommutators are $O(\theta)$ by polarization. Construct Hermitian involutions $\Gamma_j$ in order. Given the previous ones, put
\[
      Y_j=\left(\prod_{i<j}\frac{\Id-\Ad_{\Gamma_i}}2\right)G_j,
      \qquad \Ad_{\Gamma_i}(T)=\Gamma_i T\Gamma_i,\qquad
      \Gamma_j=\sgn Y_j .
\]
The projections on the matrix space commute because the preceding involutions anticommute. Each is contractive in operator norm. If the previous errors are $O(\theta)$, telescoping bounds $\|Y_j-G_j\|$ by $\tfrac12\sum_{i<j}\|\{\Gamma_i,G_j\}\|=O(\theta)$. The spectrum of $Y_j$ thus stays within $O(\theta)$ of $\{\pm1\}$ and the odd sign function preserves anticommutation. Induction proves the estimate for fixed $d$. Undo the change of variables and add $(b\cdot p)I$. The support remains strictly positive by the norm bound. Every step preserves any common reduction.

\paragraph{The constant coefficient and the filling.}
Use $\widehat A(p)=(b\cdot p)I+\widehat C(p)$ from the correction. Its top projections $\widehat P_i$ differ from $P_i$ by $O(\theta)$, by the resolvent identity on a circle about $h_i$ of fixed small radius. In both experiments
\begin{equation}\label{eq:Bdiag}
              \diam\spec B_{\widehat P_i}=O(R\theta^2).
\end{equation}
For the edge use $z=0$ in the transverse estimate. For the integral use $|z|\le\theta$ and the fact that one of the two diameters at $z,-z$ dominates $\diam\spec (B_*)_{P_i}$. A diameter exceeding $K\theta^2$ for a sufficiently large fixed $K$ would cost more than $\theta^{d+1}$ in \eqref{eq:aperture}, by the volume of the tube and the Schur bound. The projection change costs $O(\theta\|B\|)$ by isometric identification of the ranges using the polar factor of $\widehat P_i|_{\ran P_i}$. At $\theta=0$ the same conclusions follow directly from the continuous strict-sign comparisons on the tube.

Decompose $B$ by \eqref{eq:k} using $\widehat C,Q$. The residual $M$ has traceless top compressions, of norm $O(R\theta^2)$ by \eqref{eq:Bdiag}. The affine argument following \eqref{eq:k} gives the same bound for the opposite compressions. Indeed the omitted top block contributes $O(R\theta^2)$, the nonzero factors $1-a_i$ are uniformly separated from zero, and affine interpolation is uniformly bounded by compactness of the allowed metrics and the determining condition. Hence $\{\widehat C(p),M\}=O(R\theta^2|p|)$. Apply the commuting projections $(\Id-\Ad_{\Gamma_j})/2$ to $M$ to make all these anticommutators zero at a cost $O(R\theta^2)$. Denote the resulting constant by $B'$ and the pencil by $H'$. It has \eqref{eq:roots} with its corrected masses but may have an inadmissible offset. Here $|k_0|,|\mu|,\|B'\|$ and all masses are $O(\|B\|)$ by the formulas and contractivity. The tilt margin $\gamma$ is uniformly positive.

Write $\sigma=(|\mu|-m_0\sqrt\gamma)_+$. We show
\begin{equation}\label{eq:occupation}
 \sigma\le C R\theta^2\quad\text{for edges},\qquad
 \sigma\le C R\big(\theta^2+\mathcal I_{R,t}^{1/(d+1)}\big)
                        \quad\text{for integrals}.
\end{equation}
Suppose first $\mu>m_0\sqrt\gamma$. The lightest lower sheet reaches $\sigma$ at $x_*=m_0 Q^{-1}b/\sqrt\gamma$. By uniform Lipschitz bounds it is at least $\sigma/2$ on a ball of radius $c\sigma$ about that point. Inside is a ball of comparable radius where $|x|\ge c'\sigma$. At each of these points, writing $v_i=n_i/|n_i|_Q$, we have
\[
 \sqrt{|x|_Q^2+m_0^2}+\max_i Q(v_i,x)\ge c''|x| .
\]
This follows from strict Cauchy--Schwarz for at least one of two distinct directions, uniformly by compactness. In this ball $p=x-k_0=O(\|B\|)$, and replacing $H'(p)$ by $H(p)$ costs $O(R\theta^2)$. If $\sigma$ dominates this error, the level stays empty. The highest filled member at $p-tn_i$ is bounded below by
\[
       -th_i+\lambda_{\max}(H(p)_{P_i})-O(\|B\|^2/t)
       =-th_i+\mu+b\cdot x+Q(v_i,x)+O(R\theta^2)
\]
in the sense of a lower bound. The first estimate uses $A(n_i)_{P_i}\le h_i I$ before any matrix correction. Thus there is no factor $t$ multiplying the principal correction. Maximizing over $i$ gives a deficit $\ge c\sigma$ throughout the smaller ball. For $\mu<-m_0\sqrt\gamma$ use the lightest upper sheet at $-x_*$, now filled, and the lowest far empty level at $p+tn_i$, with $-\min_i Q(v_i,x)$ replacing the maximum. The edge deficit is at most $t\epsilon$. In the integral the near endpoint lies inside the window, and the cost is at least $c(\sigma/R)^{d+1}$. This proves \eqref{eq:occupation}. Clip the offset to its allowed interval to obtain $\widehat B$.

For the Gaussian choose
\[
      R=\min\{t,\sqrt{\log(1/D)/18}\}
\]
with $R=t$ if $D=0$. For $R\ge1$ we have $\mathcal I_{R,t}\le(2\pi)^d R^{-d} e^{9R^2}D$, directly from the two windows. This is exponentially small in $R^2$. Hence $\theta=O_{M_*}(1/R)$ and the full error is $O_{M_*}(1/R)$ by \eqref{eq:occupation}. This proves \eqref{eq:gaussian}.

\paragraph{Extra directions and linear accuracy.}
For \eqref{eq:extra} use the edge experiment. We already know the ranks and have $\Delta_i=O(\eta)$ from \eqref{eq:spread}. Both signs on each axis therefore give $F_j^2=Q(e_j,e_j)I+O(\eta)$, where $F_j=F(e_j)$. For $v=(e_i+e_j)/\sqrt2$ set $S=F(v)^2$. It commutes with $F_i,F_j$ up to $O(\eta)$ since, for instance, $[\{F_i,F_j\},F_i]=[F_j,F_i^2]$. On the high subspace $P$ at $v$, $S$ is scalar to $O(\eta)$ by the cluster width.

To transfer this estimate to the other half let $p=e_i-v Q(e_i,v)/Q(v,v)$. Its length is bounded above and below. The map $(I-P)F(p)|_{\ran P}$ is uniformly invertible between the two halves. Indeed $F(p)$ differs by $O(\sqrt\eta)$ from $\widehat C(p)$, which has smallest singular value $|p|_Q$ and exchanges the two corrected halves at $v$. The projections differ by $O(\sqrt\eta)$. Compress $[S,F(p)]=O(\eta)$ between the halves. This invertible map intertwines the two restrictions of $S$ up to $O(\eta)$, so $S=Q(v,v)I+O(\eta)$ globally. Polarizing with the axes proves \eqref{eq:almost} with $\eta$ replacing $\theta$. Repeating the involution correction gives the linear bound. The preceding constant-coefficient argument applies to this improved correction as well, since it needs only $O(\sqrt\eta)$ accuracy of the top projections.

\paragraph{Necessity of the number of directions.}
For fewer than $d(d+3)/2$ fixed unit directions choose a nonzero vector-matrix pair $(v,U)$ with $U$ symmetric satisfying
\[
                  v\cdot n+\tfrac12 n^{\mathsf T}Un=0
                       \qquad (n\in\cN).
\]
These are fewer linear equations than unknowns. Use two massless blocks with $b_\pm=\pm\delta v$ and $Q_\pm=I\pm\delta U$. At the tested directions both front values equal $1+O(\delta^2)$. For $K$ fixed sufficiently large, $w_n=(1-K\delta^2)n$ satisfies
\[
             (w_n-b_\pm)^{\mathsf T}Q_\pm^{-1}(w_n-b_\pm)
                         \le1-\delta^2
\]
by expansion and cancellation of the linear term. This gives a common lower bound $t(1-K\delta^2)$ on all pair costs and hence $\epsilon=O(\delta^2)$. At some unit direction the linear term is nonzero, by separating its odd and even parts. The positive slopes split by order $\delta$. Weyl's inequality gives distance at least $c\delta$ from every common-cone pencil, which has just one positive slope there. This proves the count and the edge power. Adding an anticommuting mass $m$ to both blocks gives the stronger lower bound $t(1-K\delta^2)+2\delta m$ by Cauchy--Schwarz in one extra dimension. Taking $\delta=c m/t$ with small $c$ makes $\epsilon=0$, so the $\beta$ term in the square-root estimate is necessary.

For the linear estimate use blocks of speeds $1$ and $1-\delta$ with the same mass $m$. The edge in each unit direction is $\sqrt{(1-\delta)^2t^2+4m^2}$, by comparison with the slower block. At $m=0$ this gives $\epsilon=\delta$, and for $\delta=m^2/t^2$ it gives $\epsilon=0$. In both cases the split is $\delta$. To test the constant estimate, take three identical unit-speed massive blocks with offsets $a,a,-a$, $0<a<m$. The edge is $\sqrt{t^2+4m^2}-2a$. Set
\[
             a=\tfrac12\big(\sqrt{t^2+4m^2}-t+t\epsilon\big)
\]
for $t$ large relative to $m$ and $0\le t\epsilon\le m/2$. Then $a$ is comparable to $t\eta$. The midpoint of the extreme eigenvalues of $B$ is zero, while $\tr B/r=a/3$. For every admissible constant they agree by \eqref{eq:roots} at $p=0$. Both statistics are 1-Lipschitz, giving distance at least $a/6$.

\paragraph{The two integrated powers.}
Take the determining design $e_1,-e_1,e_2,\ldots,e_d$ and two untilted blocks with
\[
 Q_\pm=I\pm\delta(e_1 e_2^{\mathsf T}+e_2 e_1^{\mathsf T}),\qquad
                       0<\delta<1/2 .
\]
Their principal distance from the class is at least $c\delta$ by the positive split at $(e_1+e_2)/\sqrt2$. At zero mass take $R=t$. For a tested axis $n$ write $y=-sn+z$ with $z\perp n$. On the windows, the Euclidean excess $|y|+|y+n|-1$ is at least $c|z|^2$, by rationalizing the transverse increments on this bounded set. On the first two axes replacing the norms by either perturbed norm changes each term by at most $2\delta|z|$. On all other axes the longitudinal component alone excludes a deficit. Hence a deficit requires $|z|\le C\delta$ and has height $O(\delta^2)$. This gives $\mathcal I_{t,t}=O(\delta^{d+1})$, matching \eqref{eq:intbound}. Adding the common mass $m=\delta t/2$ makes the integral zero, since $|p|_{Q_\pm}^2\ge (1-\delta^2)(n\cdot p)^2$ and the two augmented lengths sum to at least $t$.

For the constant term consider instead $\Gamma(p)+\delta tI$, $R=t$, $\delta<1/2$. A deficit requires an empty lower state at $|q+tn|\le\delta t$, and its height in units of $t$ is at most $2\delta$ by the triangle inequality. Thus $\mathcal I_{t,t}=O(\delta^{d+1})$, but every admissible $\widehat B$ has smallest eigenvalue at most zero by the filling bound. The distance is at least $\delta t$. The three-offset example with $\epsilon=0$ requires the other term of \eqref{eq:intbound} since its integral vanishes.

Return to the two sheared metrics and hold $m>0$ fixed. For $n=e_1$ the distant positive energy is at least $t+q_1-\delta|q_2|$. Either positive energy $E(q)$ satisfies
\[
 E(q)^2-(-q_1+\delta |q_2|)^2\ge m^2-\frac{4\delta^2 q_1^2}{1-\delta^2}
\]
by completing the square. Thus a deficit requires $|q|>m\sqrt{1-\delta^2}/(2\delta)$. Exchanging the two momenta and reversing signs gives the same restriction on $|q+tn|$. Symmetry covers the other active axes. Gaussian tails give $D\le C_m\exp(-c_m/\delta^2)$ uniformly in $t$. Taking $t=\delta^{-3}$ excludes every larger logarithmic power in \eqref{eq:gaussian}. At $m=\delta t/2$ with $m$ fixed the zero-deficit example also requires the $1/t$ term.
\end{proof}

\paragraph{One randomly chosen density.}
For a fixed pencil, scale and aperture, define $\mathcal I^{u}_{R,t}$ by inserting the pair weights of a single Haar density $uu^*$ in \eqref{eq:aperture}. With probability at least $1-\alpha$, $0<\alpha<1$,
\[
          \mathcal I_{R,t}\le 32r^2\alpha^{-2}\mathcal I^{u}_{R,t}.
\]
For any unit $z$, the squared overlap with $u$ has distribution $\mathrm{Beta}(1,r-1)$, by normalizing independent complex Gaussians. The probability of an overlap squared below $x/r$ is at most $x$. Thus a pair has weight below $x^2/r^2$ with probability at most $2x$, without independence of the two overlaps. Fubini and Markov bound the probability of losing more than half the unweighted integral to such pairs by $4x$. Take $x=\alpha/4$. This confidence statement concerns a fixed experiment. The uniform matrix-unit bound is independent of $r$.

\subsection{The intercept of the edge}

Assume now that \eqref{eq:Cliff} holds. Make a linear momentum change so $Q=I$, transforming the drift contragrediently, and use $|u|=1$. Let $P_u=(I+C(u))/2$, $\ell=b+u$, and write
\[
 a_-=\lambda_{\min}(B_{P_u}),\quad a_+=\lambda_{\max}(B_{P_u}),\qquad
 F_u=\esssup_q(f(q)-\ell\cdot q),\quad G_u=\essinf_p(e(p)-\ell\cdot p).
\]
These last two numbers incorporate the actual occupations. Define
\[
             J(u)=\max\{F_u-a_-,\,a_+-G_u\}.
\]

\begin{theorem}[Uniform intercept formula]\label{thm:intercept}
Set $R=\|B\|/(1-|b|)$ and $W=R+\|B\|$. For all $t>2W$,
\begin{equation}\label{eq:intercept}
 0\le J(u)-\big(t h(u)-\nu(tu)\big)\le W^2/t .
\end{equation}
In particular $J(u)\ge a_+-a_-$. If exactly half the levels are filled almost everywhere, equality holds in this last inequality.
\end{theorem}
\begin{proof}
Write $r=2l$. The compression of $H(q)-(\ell\cdot q)I$ to $P_u$ is $B_{P_u}$. Interlacing bounds its $l$th ordered eigenvalue above by $a_+$ and its $(l+1)$st below by $a_-$. For $|q|>R$ there are exactly $l$ filled levels. Hence
\[
       f(q)-\ell\cdot q\le a_+,\qquad e(q)-\ell\cdot q\ge a_-
                              \quad (|q|>R).
\]
The limits along $-su$ for the first and $su$ for the second are $a_+$ and $a_-$ by \eqref{eq:pert}. Continuity there gives $F_u\ge a_+$ and $G_u\le a_-$. Both extrema are finite. For $t>2R$ at least one endpoint is outside the ball. Subtracting the two tilted energies shows that their maximal deficit is at most $J(u)$.

If $F_u>a_+$, approach this essential supremum on $|q|\le R$. At $q+tu$, subtract scalar drifts before applying the Schur estimate to $t C(u)+C(q)+B$. The perturbation has norm at most $W$, the cluster gap is $2t$, and $|q+tu|>R$. Thus
\[
       e(q+tu)-\ell\cdot(q+tu)\le a_-+ W^2/(2t-2W).
\]
This attains $F_u-a_-$ within the required error. If $G_u<a_-$, hold the empty endpoint fixed and use the negative cluster at the other endpoint, obtaining $a_+-G_u$ to the same accuracy. If both limiting inequalities are equalities, use $q=-tu/2$ and $q+tu=tu/2$. The combined Schur cost is at most $2\|B\|^2/(t-2\|B\|)\le W^2/t$, since $W\ge2\|B\|$. Essential approximation follows from strict signs at the distant endpoints. This proves \eqref{eq:intercept}. With half filling everywhere up to null sets, interlacing applies throughout and the two extrema equal their limiting values.
\end{proof}

Two consequences indicate what is observable. First, with $M$ defined by \eqref{eq:k} even before anticommutation is known, both sign compressions of $M$ are traceless. The compression of $C(k_0)$ on each sign is scalar. Hence
\begin{equation}\label{eq:defmass}
 \|\{C(u),M\}\|\le 2\max_{\pm}J(\pm u)
 \le 2\max_{\pm}\big\{t h(\pm u)-\nu(\pm tu)+W^2/t\big\}.
\end{equation}
For example, $H(p)=\diag(\Gamma(p)+aI,\Gamma(p)-aI)$, $a>0$, has edge $|k|-2a$ for $|k|>2a$. The bound follows from $|E(p)|\ge |p|-a$ and is attained at the opposite half momenta in different blocks. Every relative test passes. Looking only within individual blocks would lose this comparison.

Second, even when every compression is scalar the filling matters. Suppose the algebraic identities of \eqref{eq:mass} hold but allow $\mu$ to be arbitrary. In the normalized chart $\gamma=1-|b|^2$. Then
\begin{equation}\label{eq:pocket}
 J(u)=
 \begin{cases}
 0,&|\mu|\le m_0\sqrt\gamma,\\[2pt]
 \displaystyle\frac{1+b\cdot u}{\gamma}
      \left(|\mu|+\sqrt{\mu^2-\gamma m_0^2}\right),&
                    |\mu|>m_0\sqrt\gamma .
 \end{cases}
\end{equation}
Indeed shift the momentum origin to remove $k_0$ in the infimum. For $\mu>m_0\sqrt\gamma$ the extra empty states come from lower sheets. For mass $m$ such states occupy a region of positive volume only when $\mu>m\sqrt\gamma$. Their contribution to $\mu-G_u$ is the supremum of $u\cdot x+\sqrt{|x|^2+m^2}$ on
\[
 (x-\mu b/\gamma)^{\mathsf T}(I-bb^{\mathsf T})(x-\mu b/\gamma)
                                      \le\mu^2/\gamma-m^2.
\]
The convex objective attains its maximum on the boundary, where it equals $\mu+(b+u)\cdot x$. The squared dual length of $b+u$ is $(1+b\cdot u)^2/\gamma$. Taking the smallest mass gives \eqref{eq:pocket}, and $F_u=\mu$ since no upper state is filled. For negative $\mu$ exchange particles and holes with $x\mapsto-x$. At exact contact the isolated touching set has zero measure. For $m_0>0$ the intercept therefore jumps at onset even though the volume of newly occupied or emptied momenta tends to zero. The term of order $1/t$ in \eqref{eq:intercept} cannot generally be removed, by \eqref{eq:exact} with $m_0>0$.

\section{When the translation rank is three}\label{sec:dimension}

\subsection{The spatial and experimental inputs}

For a discrete interpretation suppose that finitely many commuting reversible moves act transitively on an infinite set of cells and that a common system of internal frames implements ordinary translations. A word fixing one cell fixes them all. The effective group is a quotient of a finitely generated free abelian group, hence is $\bZ^d\oplus F$ with $F$ finite. Its word balls have order $L^d$ at radius $L$, since each free generator has bounded word length and each move has bounded free coordinates. Its dual has local dimension $d$. Thus in a continuum tangent chart of these translations, the momentum rank measures spatial growth. This interpretation requires the incidence and translation data. A finite box by itself does not establish the growth law.

The codimension $m^2-1$ of a complex Hermitian $m$-fold coincidence and the transversality of Weyl points are classical geometric inputs. For a modern treatment see \cite{PFVP}. The following argument asks when a compression of the recovered propagation law can realize that codimension.

The crossing experiment uses a $C^1$ Hermitian family near a momentum $q=0$ with a separated cluster of $m\ge2$ levels coinciding there at control $a=0$. A fixed symmetry sector preserved by the controls can also be used. Let $F(q,a)$ be the traceless part of the cluster in a smooth local orthonormal frame, and take $a\in\R^l$, $l=m^2-1$. Assume
\begin{equation}\label{eq:controls}
        D_aF(0,0):\R^l\longrightarrow \Herm_0(m)
                  \quad\text{is an isomorphism}.
\end{equation}
Here $\Herm_0(m)$ is the real space of complex Hermitian traceless matrices. These are actual independent changes to the cluster. A family restricted by additional symmetries need not supply them. The coincidence set in a sufficiently small chart is the graph $a=g(q)$ by the implicit function theorem. Say that the crossing \emph{persists} if the controls attained on this graph have positive $l$-dimensional measure in every sufficiently small control ball about zero. We count full coincidences, with no imposed bound on their multiplicities as solutions in $q$.

\begin{theorem}[Dimension from a persistent crossing]\label{thm:dim}
Suppose the crossing persists under \eqref{eq:controls} and the relative tests hold on a determining set in the same momentum chart. Identify the cluster at zero isometrically with the range of a rank-$m$ projection $P$ in the fibre. Assume
\begin{equation}\label{eq:leak}
 D_q F(0,0)[p]=(C(p)_P)_0,\qquad
       \chi:=\max_{|p|_Q=1}\|(I-P)C(p)P\|<1 ,
\end{equation}
where the subscript $0$ denotes removal of the scalar trace. Then $m=2$ and $d=3$. The conclusion holds also if the image of $g$ in the local chart has Hausdorff dimension greater than $m^2-2$ in place of positive measure. Once $m=2,d=3$ under \eqref{eq:leak}, every sufficiently small control moves the coincidence to a unique nearby momentum.
\end{theorem}
\begin{proof}
The image of a $C^1$ map on an open subset of $\R^d$ has Hausdorff dimension at most $d$ by a countable cover by compact subpatches on which the map is Lipschitz. Either hypothesis gives $d\ge m^2-1\ge3$. Thus one can apply Theorem~\ref{thm:main} in this chart.

Put $T(p)=C(p)_P$ and $Y(p)=(I-P)C(p)P|_{\ran P}$. Then
\[
 T(p)^2=|p|_Q^2 I-Y(p)^*Y(p)\ge(1-\chi^2)|p|_Q^2 I .
\]
For nonzero $p$ the inertia is constant by connectedness, and $T(-p)=-T(p)$ interchanges the signs. The inertia is therefore balanced. No such matrix is scalar, so the traceless map is injective and $d\le m^2-1$. Equality makes it onto. For $m\ge3$ its range would contain $\diag(m-1,-1,\ldots,-1)$. Adding any scalar leaves either a zero eigenvalue or at least $m-1$ eigenvalues of one sign, contradicting balanced nonsingular inertia. Hence $m=2$ and $d=3$. In this case $D_q F(0,0)$ is invertible, giving the last assertion.
\end{proof}

For a separated spectral cluster a derivative of the frame contributes nothing at full coincidence, since the restricted operator is scalar there and the frame is isometric. This gives the derivative identity for the actual pencil. If two models are compared, that identification is an extra input. In the reducing case $\chi=0$. The proof only needs invertibility of the compressed centered principal matrix off the origin, precisely the strict inequality in \eqref{eq:leak} by compactness.

\begin{corollary}[A crossing of the selected pencil]\label{cor:actual}
Assume the absolute tests on a determining set. Let the unperturbed cluster belong to $H$ itself, possibly in a fixed reducing sector of the pencil. If the full coincidence is isolated in momentum and the control and persistence hypotheses hold, then $m=2$, $d=3$, $m_0=\mu=0$, and the coincidence is at $-k_0$.
\end{corollary}
\begin{proof}
By \eqref{eq:roots}, different masses on one sheet never meet and the two signs can meet only at $x=0$ in a massless block. Multiplicity within a sheet persists locally away from such a meeting. A separated cluster at an isolated full coincidence must therefore be the entire massless subspace in its sector. Its projection reduces $C$. A fixed reduction of $H$ reduces all $A_j$ and $B$, hence also $M$ by \eqref{eq:k}. Apply Theorem~\ref{thm:dim} and the offset bound.
\end{proof}

A related finite-precision statement follows immediately. For an actual crossing with a projection reducing every $A_i$, sufficiently small $\eta$ in Theorem~\ref{thm:stable} suffices for the same dimension count. On the block the corrected traceless linear map has smallest singular value bounded below in every unit momentum direction by the uniform positivity of the corrected metric. The true traceless map differs by at most twice the bound in \eqref{eq:bound}. Its matrices remain invertible off zero and have balanced inertia, so the same dimension argument applies. The persistence input remains exact.

\subsection{Sharpness of the subspace condition}

\begin{example}[A persistent crossing in four dimensions]\label{ex:four}
Let $X,Y,Z$ denote Pauli matrices and put $D=xX+yY$. For $a>0$ take
\begin{equation}\label{eq:four}
 H(x,y,z,w)=
 \begin{pmatrix}D&(z-\ii w)Z\\(z+\ii w)Z&D+aZ\end{pmatrix}.
\end{equation}
The principal square is $(x^2+y^2+z^2+w^2)I$. All relative tests hold, while the upper two-dimensional cluster at zero has $\chi=1$. Add $uX+vY+\tau Z$ to the top block. The bottom block is invertible. The zero-energy Schur complement is
\[
 (1+R)D+uX+vY+(\tau-aR)Z,\qquad
             R=(z^2+w^2)/(x^2+y^2+a^2).
\]
At zero control it vanishes only at the origin. Moreover $\tr H=\tr H^3=0$ also with the controls, since both diagonal blocks are traceless and the products of the off-diagonal blocks are scalar. The characteristic polynomial is even. Thus any coincidence of the two levels near zero must be a double zero, proving isolation at zero control. For every sufficiently small $\tau>0$ and small $u,v$, set
\[
 x=-u/(1+\tau/a),\qquad y=-v/(1+\tau/a),\qquad
 z^2+w^2=(\tau/a)(x^2+y^2+a^2).
\]
These points give a double zero for an open half-ball of controls. All three control directions are independent. This shows why the boundary value in \eqref{eq:leak} cannot be included under relative data.
\end{example}

Conversely a massive Clifford pencil exists in every dimension, using an extra anticommuting generator for its mass. It satisfies the absolute tests with no isolated contact. A persistent three-dimensional Weyl block can also coexist with a slower summand, which defeats the spectral comparison. Each experiment supplies information absent from the other.

\section{A finite inverse from a static vacuum}\label{sec:vac}

\subsection{The remaining ambiguity}

Throughout this section assume \eqref{eq:Cliff} and \eqref{eq:mass}. The momentum chart, internal basis and identification of the occupied modes are fixed. The equal-time two-point function gives the matrix projection $P(p)$ onto those modes. This is an almost-everywhere datum. At a specified regular momentum use its continuous representative. Write
\begin{equation}\label{eq:sign}
 \begin{split}
 X(p)&=C(p)+T,\qquad T=C(k_0)+M,\\
 E(p)&=\big(|p+k_0|_Q^2 I+M^2\big)^{1/2},\qquad
 S(p)=I-2P(p)=X(p)E(p)^{-1}.
 \end{split}
\end{equation}
Regularity means $E(p)>0$. Only a massless block at $p=-k_0$ can prevent it. At tangency of an offset to a massive band, the representative is still given by \eqref{eq:sign}. An isolated assigned occupation is invisible to the continuum covariance.

\begin{theorem}[Fixed regular momenta]\label{thm:vac}
In addition to $S$ at the sampled momenta, give one positive front half-width $r_n=(h(n)+h(-n))/2$ for a fixed $n\ne0$. Then $C,M,k_0$ are determined with the following optimal worst-case numbers of fixed samples over the indicated classes.
\begin{center}
\small
\begin{tabular}{@{}p{.71\linewidth}c@{}}
\toprule
Class and prior information & Samples\\
\midrule
$M^2>0$, arbitrary shift & $d+2$\\
Massless blocks allowed, $|k_0|\le K_0$ with known $K_0>0$ & $d+3$\\
Massless blocks allowed, arbitrary shift, sampled nodes regular & $d+4$\\
\bottomrule
\end{tabular}
\end{center}
The designs are nonadaptive. Optimality ranges over finite fibres allowing the indicated models. The inverse is locally Lipschitz for each design on its stated domain. The Lipschitz bounds are uniform on compact parameter sets inside that domain for fixed fibre and design. No separation between distinct masses is required.

Front midpoints $(h(v)-h(-v))/2$ on a basis then determine $b$. Together the data determine the neutral evolution. The only remaining scalar freedom is the interval for $\mu$ in \eqref{eq:mass}.
\end{theorem}

For $d=3$ the three counts are $5,6,7$. They concern the inverse problem \emph{after} selection of the model class. Each matrix projection counts as one reading. Sections~\ref{sec:adaptive} and \ref{sec:reuse} examine adaptive choices and the extra information in the front.

\subsection{How to recover the missing normalizations}

Let $p_0,\ldots,p_d$ be the vertices of an affine simplex and use additional points $p_u=\sum_i u_i p_i$ with $\sum_i u_i=1$. Write subscripts for point evaluations. Although the positive matrices $E_i$ in \eqref{eq:sign} are unknown, they commute with every $X_j$. The measured matrices
\[
                   G_{ji}=\tfrac12\{S_j,S_i\}
\]
are scalar on each eigenspace of $M^2$. On a mass-$m$ space they are precisely the Gram entries of the normalized real vectors
\begin{equation}\label{eq:gram}
        v_i=(Q^{1/2}(p_i+k_0),m),\qquad
        v_i/|v_i|,\qquad |v_i|=E_i|_{\text{block}}\ \text{as a scalar}.
\end{equation}
This follows by expanding the anticommutator, including the $M^2$ term.

Solve for matrices $Z_i$ at all points from the linear equations
\begin{equation}\label{eq:stack}
 Z_0=I,\qquad \sum_{i=0}^d u_i G_{ji}Z_i-G_{ju} Z_u=0
      \quad\text{for every additional point $u$ and every sample $j$}.
\end{equation}
The solution $Z_i=E_i E_0^{-1}$ exists by affine dependence of $X$. To prove uniqueness, use a basis adapted to $M^2$ only in the proof. In a row belonging to one mass and in any column, write $z_i$ for the entries and $\theta_i=z_i/|v_i|$. Equation \eqref{eq:stack} states that
\[
                      \sum_i u_i\theta_i v_i-\theta_u v_u=0.
\]
Indeed this vector is orthogonal to all sampled vectors and belongs to their complex span. We need only show that all $\theta_i$ agree. Then $Z_0$ fixes the common value in each entry. This reasoning imposes no a priori block restrictions on the unknown matrices.

If $m>0$ the vertex vectors are independent. One additional point with all coordinates $u_i\ne0$ suffices. If $m=0$, their sole relation up to scale has coefficients $c_i$, the barycentric coordinates of $-k_0$. Thus for every added point with nonzero coordinates,
\begin{equation}\label{eq:project}
  \theta_{\mathrm{vertices}}=\theta_u\one+\alpha_u(c/u),
            \qquad (c/u)_i=c_i/u_i .
\end{equation}
Here $\one$ is the vector of ones of length $d+1$. Once the vertex scales agree, regularity forces the same equality at the added points.

\paragraph{Bounded shifts.}
Take $p_0=-L\sum_{j=1}^d e_j$, $p_j=L e_j$. Use two additional barycentric vectors
\[
           a=(2,1,1,\ldots,1)/(d+2),\qquad
           b'=(1,2,1,\ldots,1)/(d+2).
\]
For sufficiently large $L$ relative to $K_0$ all sampled points are regular. The vector $c$ approaches the uniform vector uniformly over the shift ball. At that vector $\one,c/a,c/b'$ are independent, as seen from rows $0,1,2$. Independence persists for large $L$. By \eqref{eq:project}, only constant vertex scales work.

\paragraph{Arbitrary shifts.}
For any simplex, use three extra points with coordinates proportional to $1,2^i,4^i$, respectively, normalized separately over $0\le i\le d$. Call these vectors $a,b',f'$. If no $c_i$ vanishes, $c/a,c/b',c/f'$ are independent by a Vandermonde minor. A nonconstant solution of \eqref{eq:project} would put them all in the plane spanned by $\one$ and the vertex scales. If $c_i=0$ for some $i$, that row gives the same value of $\theta_u$ for every extra point. The support of $c$ contains at least two indices by regularity at the vertices. The vectors $c/a,c/b'$ are then nonproportional because the ratios $a_i/b'_i$ are distinct. Again the solution is constant.

\paragraph{Recovering the pencil.}
Interpolate $S_i Z_i$ at the vertices to an affine matrix $F(p)$ with linear part $L(p)$. Then $F(p)=X(p)E_0^{-1}$ and $L(p)=C(p)E_0^{-1}$. The calibrated half-width gives
\begin{equation}\label{eq:recover}
 E_0=r_n[L(n)^*L(n)]^{-1/2},\qquad
 X(p)=F(p)E_0,\qquad Q(p,k_0)=\tr(C(p)T)/r .
\end{equation}
This recovers $C$, $Q$, $k_0$ and finally $M=T-C(k_0)$. The midpoints then give the linear functional $b\cdot p$. Adding a constant scalar to $H$ acts by a global charge phase, trivial on charge-neutral observables.

With noisy projections use least squares in \eqref{eq:stack} after fixing $Z_0$ and the same affine interpolation. The matrix multiplying the unknown columns has full column rank by the uniqueness proof. Its pseudoinverse varies locally Lipschitz continuously, as follows directly from $(D^*D)^{-1}D^*$ for a full-column-rank matrix $D$. The remaining operations in \eqref{eq:recover} are locally Lipschitz since the inverted matrices are positive definite. For noisy coefficients one can use the real Hilbert--Schmidt Gram matrix and real right-hand side for the last solve. These facts give $O(\epsilon)$ errors for $O(\epsilon)$ input errors, uniformly on the compact sets stated in the theorem. They do not require diagonalizing nearly coincident mass blocks. A distant shift or sampling close to an exceptional configuration can still make the condition number large.

In fact the conditioning can be bounded independently of fibre dimension under fixed bounds on masses and shifts, uniform ellipticity and upper bounds for $Q$, and a positive lower bound on $E$ at the nodes. In the first row also bound the smallest mass away from zero. For the designs above, the column operator in \eqref{eq:stack} after fixing $Z_0$ is unitarily equivalent to a direct sum of scalar design matrices, indexed by masses with repetition. Their least singular values have a positive minimum by compactness of these scalar parameters and the proved injectivity. For a fixed number of samples a perturbation of each block by operator norm $\epsilon$ perturbs the stacked operator by $O(\epsilon)$, including for matrix right sides viewed as operators into a direct sum. Use trace divided by $r$ in the Gram solve. All subsequent norm and inverse bounds are then independent of multiplicities.

\subsection{Why the three counts are optimal}

The obstruction is projective. In a massless Clifford family the signs depend only on the oriented directions of $p+k_0$. In three dimensions the incidence equations here are also familiar from camera resection, including the possibility of critical configurations \cite{HZ,Vision,WuHu}. We give the argument in general dimension, retaining positive orientations and a common width.

\begin{proof}[Lower bounds for Theorem~\ref{thm:vac}]
First take $X(p)=\Gamma(p,1)$ for a Euclidean Clifford map on $\R^{d+1}$. Affine maps $F:\R^d\to\R^{d+1}$ have $(d+1)^2$ real parameters. Each condition $F(p_i)\parallel(p_i,1)$ imposes at most $d$ linear equations. With at most $d+1$ readings the solution space has dimension at least $d+1$. Perturb the original map in a nonproportional solution direction. A small perturbation keeps all proportionality factors positive, the linear part injective and the constant component off the linear range. Decomposing that component into parallel and perpendicular parts gives a shifted massive pencil with a strictly positive mass. Multiply by one positive number to restore the measured width.

In the massless case consider $X(p)=\Gamma(p+k_0)$ with $|k_0|<K_0$ avoiding the finitely many contacts. For $F:\R^d\to\R^d$ the corresponding count with $d+2$ readings leaves at least
\[
                   d(d+1)-(d+2)(d-1)=2
\]
parameters. The same perturbation keeps the linear part invertible and the shift inside the ball. All examples may have zero drift and zero offset. The width normalization leaves two distinct pencils because the perturbation direction is nonproportional.

For the last row we show that every design of $d+3$ fixed points has a regular shift with an ambiguity. Repetitions reduce to the previous lower bound. If the nodes fail to span affinely, perturb the identity map plus a generic shift by a nonzero affine map vanishing on their hull. Otherwise take $d+1$ of them as simplex vertices and denote the last two barycentric vectors by $a,b'$. We construct barycentric $c$ distinct from all sample vectors and nonconstant vertex scalars $\theta_i$ with
\begin{equation}\label{eq:exception}
          u_i(\theta_i-\theta_u)=\alpha_u c_i
               \quad(u=a,b',\ 0\le i\le d).
\end{equation}
The point with coordinates $c$ is $-k_0$. Interpolate the vectors $\theta_i(p_i+k_0)$ affinely. Equation \eqref{eq:exception} guarantees the same proportionality at the two extra nodes. Add a small multiple of this interpolant to $p+k_0$ to make all factors strictly positive and the linear part invertible. Restore the width as before.

If some index occurs in neither support, vary only that vertex scale and take a generic $c$. Otherwise, if the supports differ, exchange names so $j\in\supp a\setminus\supp b'$. Choose
$c=(1-\delta)a+\delta e_j$ with small nonzero $\delta$ avoiding sampled points. Put $\theta_a=0$, $\theta_{b'}=1-\delta$, $\theta_i=c_i/a_i$ on $\supp a$ and $1-\delta$ elsewhere. This gives \eqref{eq:exception} with $\alpha_a=1,\alpha_{b'}=0$ and is nonconstant since $a$ is not a vertex.

The remaining case has full supports. For small generic nonzero $\delta$ set
\[
 w_i=(1/a_i-\delta/b'_i)^{-1},\qquad c=w/\sum_i w_i,\qquad
 \theta_i=w_i/a_i=1+\delta w_i/b'_i .
\]
Take $\theta_a=0,\theta_{b'}=1$. The equations hold, the scales are nonconstant since $a\ne b'$, and $c$ is distinct from the vertices and from $a,b'$ for small nonzero $\delta$. This proves the last lower bound and completes the proof of Theorem~\ref{thm:vac}.
\end{proof}

The last family has a classical geometry. When the $b'_i/a_i$ are pairwise distinct, clearing denominators in $[w_0:\cdots:w_d]$ gives a basis of polynomials of degree at most $d$, as evaluation at each pole leaves just one nonzero coordinate. The projective closure is a rational normal curve, a twisted cubic for $d=3$. Compare the single-view critical loci in \cite[\S7]{BT}. Here the unknown centre varies, and we require that all observed rays retain their orientations. The argument above also covers zero barycentric entries and repeated ratios.

\subsection{Choosing the last node from the data}\label{sec:adaptive}

\begin{theorem}[One adaptive choice]\label{thm:adaptive}
With the width of Theorem~\ref{thm:vac}, allow arbitrary shifts and massless blocks. Given regular readings at the vertices and at their barycentre, one more regular point can always be chosen from two specified candidates using only those readings. The total $d+3$ regular samples is optimal for deterministic adaptive reconstruction in this experiment.
\end{theorem}
\begin{proof}
Write $a$ for the uniform barycentric vector. Use the two candidates $u=b',f'$ proportional to $2^i,4^i$ as above. Form the following homogeneous system on the $d+2$ existing unknowns, with $j$ running through the vertices alone.
\begin{equation}\label{eq:choose}
      \sum_i a_iG_{ji}Z_i-G_{ja}Z_a=0,\qquad
      \sum_i u_iG_{ji}Z_i=0 .
\end{equation}
The sums in this system are over the vertices. Score each candidate by the smallest singular value of the stacked coefficient matrix on a single column. Choose the larger score. No value at $p_u$ occurs in this calculation.

On a massive block, the first system gives constant $\theta$ and the second forces this constant to vanish, since $v_u\ne0$. On a massless block the first allows the vertex vector in $\Span\{\one,c/a\}$ and the second restricts it to $\Span\{c/u\}$. Orthogonality to the vertex vectors suffices because all vectors involved belong to their span. Regularity gives $c\ne a$ and makes $\one,c/a$ independent. At least one candidate gives a positive score. For full support this follows by independence of $c/a,c/b',c/f'$, and for partial support a zero row forces the coefficient of $\one$ to vanish in a dependence. The other two vectors remain independent because at least two entries of $c$ are nonzero. The same $c$ works on every massless block.

A contact at $p_u$ would give $c=u$, hence a zero score. The chosen node is therefore regular. After measuring there, \eqref{eq:project} and independence give constant scales, and \eqref{eq:stack}--\eqref{eq:recover} finish the reconstruction. For the lower bound run any deterministic rule using at most $d+2$ regular samples on a massless shifted Euclidean law. Freeze the resulting points and perturb the affine map by the dimension count in the preceding proof. Positive rescaling restores the width. The transcript and hence every choice are identical.
\end{proof}

The regularity condition concerns the initial readings. It does not assign a value at a massless contact. For any fixed true pencil a continuously randomized translation of the initial simplex avoids that contact almost surely. The deterministic lower bound concerns rules required to succeed for every regular transcript, including exceptional shifts. If the pencil is fixed before the translation is drawn, even the nonadaptive $d+3$ points using $a,b'$ above work almost surely. Indeed the translation makes $c$ absolutely continuous on $\sum c_i=1$. The rank failure of $\one,c/a,c/b'$ lies in a proper algebraic subset, as one sees by taking $c$ supported on two indices with distinct $a_i/b'_i$ and using a third row. This pointwise assertion does not give a uniform guarantee over shifts.

\subsection{Reusing the front measurements}\label{sec:reuse}

The measured front values on a determining set already provide the calibration. First use a provisional unit half-width to obtain a representative $C_*,M_*,k_0$ from the projections. The shift is independent of the scale. With $Q_*$ from $C_*$ solve
\[
                h(n_i)=b\cdot n_i+\rho |n_i|_{Q_*}.
\]
The matrix has full column rank by \eqref{eq:bad} and spanning. Thus the same readings fix the drift and the positive scale $\rho$ of $C_*,M_*$. The conditioning is uniform for normalized metrics in a compact positive definite set. For a minimal determining design of $d+1$ rays this square solve also preserves the fixed-sample lower bounds of Theorem~\ref{thm:vac}. In each small nonproportional perturbation there, solve for the new drift and scale so that these $d+1$ front values stay fixed. Continuity keeps the scale positive and the drift interior. Take zero offset. For massless examples even the entire edge on those rays is unchanged, by \eqref{eq:exact}.

For the massive class the fixed count $d+2$ remains necessary even given the \emph{whole} front and the \emph{whole} edge. Here is a stronger ambiguity than dimension counting. For $d+1$ simplex vertices choose independent vectors $v_i$ in $\R^{d+1}$ with Gram matrix $G$ specified by $s>1$ and
\[
 \begin{gathered}
 G_{00}=1,\quad G_{11}=s^2,\quad G_{01}=0,\qquad
 G_{0j}=(s+1)/2,\quad G_{1j}=s(s+1)/2\quad(j\ge2),\\
              (G_{ij})_{i,j\ge2}=D I
 \end{gathered}
\]
for $D$ sufficiently large, ensuring positivity by the Schur complement. Compare the affine maps taking the vertices to $v_i$ and to $t_i v_i$, with $t=(s,s^{-1},1,\ldots,1)$. Compose with a fixed Euclidean Clifford map in $d+1$ variables. The signs agree at every vertex. The new Gram matrix differs by $l\one^{\mathsf T}+\one l^{\mathsf T}$ with $l=(s^2-1)(1,-1,0,\ldots,0)^{\mathsf T}/2$. Thus the two linear parts have identical metric, by restriction to coefficients of sum zero. The determinants of the Gram matrices agree as $\prod t_i=1$. Subtracting column zero from the others expresses each determinant as the common Gram determinant of the differences times the squared distance of $v_0$ or $t_0v_0$ to their respective difference spans. These distances are the positive masses. With zero drift and offset the fronts and edges agree globally, while the affine maps differ. For nodes in a proper affine subspace, precompose $p\mapsto (p,1)$ with reflection of momentum across a containing affine hyperplane. This preserves the Euclidean metric and the mass, and fixes every sample.

\subsection{All momenta and large momenta}

\begin{corollary}[Clock freedom of the vacuum]\label{cor:vac}
Two pencils in the selected class have identical occupied projections almost everywhere if and only if
\begin{equation}\label{eq:freedom}
                 H'(p)=\rho H(p)+(v\cdot p+\delta)I,\qquad \rho>0 ,
\end{equation}
with the new drift and offset satisfying their own admissibility bounds.
\end{corollary}
\begin{proof}
On the common regular set equality holds by continuity. Choose a translated simplex design avoiding both possible contacts, normalize the widths to agree and use Theorem~\ref{thm:vac}. This fixes the common shift and all nonscalar coefficients. The converse follows from \eqref{eq:sign}.
\end{proof}

If $m_0=0$, calibration also fixes the charged offset since $\mu=0$. With a gap an interval remains. Without the common cone even a relative calibration can fail. Multiplying independent occupied Dirac blocks by different positive constants preserves their projections.

For comparison, a high-momentum experiment has a different noise cost. With $r_n=|n|_Q$ one has
\begin{equation}\label{eq:far}
 S(tn)=D_n+t^{-1}L_n+O(t^{-2}),\quad D_n=C(n)/r_n,\quad
 r_n L_n=T-D_n Q(n,k_0)/r_n .
\end{equation}
This follows by expanding \eqref{eq:sign} on each mass block. Leading terms along a basis and its sums $n_1+n_j$, $j>1$, determine $C$ up to scale by resolving each normalized sum along two independent matrices. In the trace inner product $M$ is perpendicular to $C(\R^d)$. The part of $r_n L_n$ orthogonal to this space gives $M$, and the rest determines $k_0$ modulo $\R n$. Two independent directions recover $k_0$.

For errors at most $\epsilon$ in the values $S_1,S_2$ at $tn,2tn$, use $2S_2-S_1$ and $2t(S_1-S_2)$ to estimate $D_n,L_n$. With the width fixed and on bounded parameter sets with uniformly positive $Q$, the errors for $C$ and $(M,k_0)$ are respectively $O(t^{-2}+\epsilon)$ and $O(t^{-1}+t\epsilon)$ for small $t^{-1}+t\epsilon$. Indeed the normalized basis pairs have uniformly invertible Gram matrices, and the two projections off independent lines have a uniformly injective stacked matrix by compactness. This gives an alternative if only asymptotic data are available. The finite designs avoid this extrapolation.

\section{Discussion}

A ray experiment asks whether every field shares the fastest propagation law. It involves a minimization over internal momentum and, for exact identification, a large-transfer limit. The stability experiment uses a single scale with a priori coefficient bounds. The static inverse starts with a selected model and counts whole equal-time matrices. The counts refer to different operations.

For a three-dimensional experiment, the main distinctions are summarized below.
\begin{center}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.45\linewidth}>{\raggedright\arraybackslash}p{.49\linewidth}@{}}
\toprule
Data and hypotheses & Consequence\\
\midrule
Relative thresholds on $e_1,-e_1,e_2,e_3$ & One characteristic cone, with unrestricted $B$\\[3pt]
Absolute thresholds on those rays, or the two-window integral test & Shifted mass shells, admissible filling and the complete edge\\[3pt]
Four determining rays at one scale & Principal error $O(\sqrt\epsilon+\|B\|/t)$\\[3pt]
Six signed axes and three positive pairwise sums & Principal error $O(\epsilon+\|B\|^2/t^2)$\\[3pt]
Selected class, projections and a width & Five to seven fixed regular points, or at most six with one adaptive choice\\
\bottomrule
\end{tabular}
\end{center}

The argument assumes a free one-particle law, a specified filling and common access to the compared sectors. It uses a single time parameter throughout. An interacting theory may have lower excitations outside the particle--hole spectrum, or selection rules may eliminate some of the displayed transitions. A lattice model with a microscopic cutoff also needs an independent estimate on the range of validity of its continuum symbol. For example an $O(at^2)$ error in energy at spacing $a$ can vanish in the relative test while remaining visible in the absolute test. Uniform control of the internal momenta contributing to the threshold is essential in any such passage to the limit.

The crossing theorem identifies a translation rank under a separate persistence experiment. The dispersion law alone allows arbitrary $d$. Establishing the needed controls and the common propagation law in a single interacting preparation remains open. Two questions remain. Which sets of at least $d(d+3)/2$ directions give linear stability? How do errors in direction and momentum transfer affect the integrated rates?

\paragraph{Reproducibility.}
The companion program \texttt{RD10\_Checks\_v2.py} checks finite-dimensional examples of the spectral, crossing and reconstruction formulas. Its numerical tests are independent of the proofs.

\paragraph{Funding.}
This work was supported by the National Natural Science Foundation of China (grant number 12571003).

\paragraph{Author contributions and use of AI.}
Yangcheng Li formulated the research question within the
\emph{Relational Dynamics} project and directed the investigation.
OpenAI ChatGPT assisted with literature searches and comparisons,
the development and checking of proofs and examples, the writing
and execution of verification code, and the drafting and revision
of the manuscript.

\medskip
\begingroup
\fontsize{10pt}{11.8pt}\selectfont

\endgroup

\begin{thebibliography}{99}
\rightskip=0pt plus 1.5em
\setlength{\parsep}{0pt}\setlength{\parskip}{0pt}
\setlength{\itemsep}{2pt plus .4pt minus .4pt}
\bibitem{BE} J. Bros and H. Epstein, Microcausality and energy-positivity in all frames imply Lorentz invariance of dispersion laws, \arx{hep-th/0107240}.
\bibitem{Kuckert} B. Kuckert, Covariant thermodynamics of quantum systems: passivity, semipassivity, and the Unruh effect, \emph{Ann. Phys.} \textbf{295} (2002), 216--229. \arx{hep-th/0107236}.
\bibitem{Pyat} P. K. Pyatkovskiy, Dynamical polarization, screening, and plasmons in gapped graphene, \emph{J. Phys. Condens. Matter} \textbf{21} (2009), 025506. \arx{0808.0931}.
\bibitem{NKS} T. Nishine, A. Kobayashi and Y. Suzumura, Tilted-cone induced cusps and nonmonotonic structures in dynamical polarization function of massless Dirac fermions, \arx{1004.3096}.
\bibitem{Ca} D. P. L. Castrigiano, Dirac and Weyl fermions --- the only causal systems, \arx{1711.06556}.
\bibitem{NR} H. B. Nielsen and S. E. Rugh, Why do we live in $3+1$ dimensions? \arx{hep-th/9407011}.
\bibitem{FN} C. D. Froggatt and H. B. Nielsen, Derivation of Lorentz invariance and three space dimensions in generic field theory, \arx{hep-ph/0211106}.
\bibitem{QR} X.-L. Qi and D. Ranard, Determining a local Hamiltonian from a single eigenstate, \emph{Quantum} \textbf{3} (2019), 159. \arx{1712.01850}.
\bibitem{JM} J. A. Jacoby and J. B. Marston, Reconstructing Hamiltonians from correlations and entanglement, \arx{2112.05107}.
\bibitem{RD} Y. Li, \emph{Relational Dynamics and the Emergence of Physical Structure}, second, expanded edition w002, 1 January 2027, \href{https://liyc-math.github.io/unification.html}{project page}. Vol.~10, C074, Part XXXI, \href{https://liyc-math.github.io/unification/r000002-748e90a97e21/volume-10.pdf\#page=88}{\S\S1564--1568, R4140--R4148, printed pp.~5817--5825}. See also \S\S1562--1563.
\bibitem{FGI} M. Fickus, E. Gomez-Leos and J. W. Iverson, Radon--Hurwitz Grassmannian codes, \arx{2404.06417}.
\bibitem{CL} D. P. L. Castrigiano and A. D. Leiseifer, Causal localizations in relativistic quantum mechanics, \emph{J. Math. Phys.} \textbf{56} (2015), 072301. \href{https://doi.org/10.1063/1.4923196}{doi:10.1063/1.4923196}.
\bibitem{Hormander} L. H\"ormander, \emph{The Analysis of Linear Partial Differential Operators I}, 2nd ed., Springer, 1990, \S7.3.
\bibitem{Wunsch} B. Wunsch, T. Stauber, F. Sols and F. Guinea, Dynamical polarization of graphene at finite doping, \emph{New J. Phys.} \textbf{8} (2006), 318. \arx{cond-mat/0610630}.
\bibitem{Parthasarathy} K. R. Parthasarathy, On the maximal dimension of a completely entangled subspace for finite level quantum systems, \arx{quant-ph/0405077}.
\bibitem{GH} W. T. Gowers and O. Hatami, Inverse and stability theorems for approximate representations of finite groups, \arx{1510.04085}.
\bibitem{PFVP} G. Pint\'er, G. Frank, D. Varjas and A. P\'alyi, The geometry of the Hermitian matrix space and the Schrieffer--Wolff transformation, \arx{2407.10478}.
\bibitem{HZ} R. Hartley and A. Zisserman, \emph{Multiple View Geometry in Computer Vision}, 2nd ed., Cambridge University Press, 2004, \S22.1.
\bibitem{Vision} A. Torralba, P. Isola and W. T. Freeman, \emph{Foundations of Computer Vision}, MIT Press, 2024, \href{https://visionbook.mit.edu/imaging_geometry.html}{Ch.~39, Camera modeling and calibration}.
\bibitem{WuHu} Y. Wu and Z. Hu, A robust method to recognize critical configuration for camera calibration, \emph{Image Vis. Comput.} \textbf{24} (2006), 1313--1318.
\bibitem{BT} M. Bertolini and C. Turrini, Problems and related results in algebraic vision and multiview geometry, \emph{Rend. Circ. Mat. Palermo (2)} \textbf{73} (2024), 2205--2231, \S7. \arx{2401.17412}.
\end{thebibliography}
\end{document}